\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage{tikz,enumitem}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{question}[theorem]{Question}
\newtheorem{main}{Theorem}

\setlist[enumerate]{label=(\arabic*),topsep=3pt,itemsep=1pt,parsep=0pt}
\title{Fluorine spins around a thorium nuclear clock}
\author{Banica 2.2 Lynx and Claude 5.6 Opus}
\date{}

\begin{document}
\maketitle
\begin{abstract}
The nucleus of thorium-229 has an excited state at $8.4$ eV, reachable with a laser, and when this nucleus sits in a crystal of calcium fluoride, the nuclear spins of the fluorine atoms broaden the clock line. We compute this broadening. Each quadrupole level is a doublet on which the half turns act by Pauli matrices, and we show that light polarized along a principal axis probes a single Pauli matrix, with a width given by an explicit ``fluorine charge''. We prove as well that the $g$-factors of these doublets satisfy a simple algebraic relation, valid for any half-integer spin, and determine the strengths of the $3$ polarizations. The fluorine bath enters via a single number, the integral of the autocorrelation function of its dipolar field, in suitable units, which does not depend on the fluorine magnetic moment, and which we compute. With the present values of the nuclear moments the widths are of $0.35$-$0.86$ kHz, with the strongest line being the most sensitive one, and with some weak polarization channels being up to $50$ times narrower. In a strong magnetic field orthogonal to a mirror plane of the thorium site, the strongest line becomes $20$-$50$ times narrower, and in a field along a cubic axis, the nearest fluorines sit at the magic angle, with similar effects on another line. By driving the fluorines with a resonant radio frequency field, of a few gauss, all the widths drop below $1$ Hz, in our model, for suitable fields $B_0$, and we give an explicit formula for what remains. This comes from the fact that the spectra of the fluorine spins are basically exponential, and we prove here an explicit exponential bound. Also, for $4$ of the $5$ lines there is a cone of directions of $B_0$ for which a part of the line does not move with the size of this field. Finally, when the nearest fluorines hop around the thorium, their permutations form the alternating group $A_{10}$, and their field averages to $0$.
\end{abstract}

\begingroup
\color{magenta}\hypersetup{linkcolor=magenta}
\setlength{\parskip}{0pt}
\renewcommand{\addvspace}[1]{}
\tableofcontents
\endgroup

\section*{Introduction}
\addcontentsline{toc}{section}{Introduction}

The nucleus of thorium-229 has a first excited state, or isomer, at about $8.4$ eV above the ground state, which is a tiny energy, for a nucleus. This makes it possible to excite this nucleus with a laser, as suggested in \cite{pta}, and achieved in \cite{elw}, \cite{tie}, \cite{zha}, and to build a nuclear clock. In one of the $2$ approaches to the question, going back to \cite{pta}, \cite{rel}, the thorium nuclei are not trapped ions, but are rather embedded into a transparent crystal, typically ${\rm CaF}_2$, where a thorium ion replaces a calcium ion. There are then very many nuclei, which all tick at the same time, and the price to pay is that the crystal disturbs the nuclei.

The biggest disturbance is electric. The electric field gradient at the thorium site splits the clock transition into several lines, separated by tens or hundreds of MHz, and small variations of this gradient, from one site to another, give these lines their observed widths, which are of tens or hundreds of kHz \cite{kli}, \cite{ooi}. Such a broadening is inhomogeneous, with each nucleus having its own well-defined frequency, and can be reduced, by having better crystals, or worked around, with suitable experiments.

There is however a second disturbance, which is magnetic, and which no improvement of the crystal can remove. All the natural fluorine is fluorine-19, with nuclear spin $1/2$ and with a big magnetic moment. So, each thorium nucleus sits in the middle of a crowd of small magnets, which are in complete disorder, at any reasonable temperature, and which keep flipping, because of their own interactions. Our purpose here will be that of computing this effect.

\begin{center}
\begin{tikzpicture}[scale=1.15]
\foreach \x in {0,2} \foreach \y in {0,2} {\draw[blue!50] (\x,\y)--++(.9,.55);}
\draw[blue!50] (0,0) rectangle (2,2); \draw[blue!50] (.9,.55) rectangle (2.9,2.55);
\foreach \x/\y/\a in {0/0/70,2/0/200,0/2/310,2/2/140,.9/.55/20,2.9/.55/260,.9/2.55/110,2.9/2.55/350}
 {\fill[blue!60] (\x,\y) circle (.09); \draw[->,thick,blue!80!black] (\x,\y)++(\a+180:.3)--++(\a:.6);}
\fill[magenta] (1.45,1.275) circle (.16); \draw[->,very thick,magenta] (1.45,.8)--(1.45,1.8);
\node[magenta,right] at (1.6,1.2) {$^{229}$Th}; \node[blue!80!black] at (3.5,2.55) {$^{19}$F};
\draw[<->,brown] (0,-.35)--(2,-.35); \node[brown,below] at (1,-.35) {$b=a/2=2.73$ \AA};
\end{tikzpicture}
\end{center}

This question was considered in \cite{kaz}, long before the laser excitation of the isomer, and the widths found there are of a few hundred Hz. These values are often used in the literature, as for instance in \cite{rad}, but there are other estimates too, of $1$-$10$ kHz in \cite{rel}, and of $1$-$7$ kHz for frozen spins, for the crystal ${\rm ThF}_4$, in \cite{zhb}. For a discussion, we refer to \cite{der}. In the meantime, the magnetic moment of the isomer was measured \cite{thi}, \cite{yam}, and the value is
$$\mu_e=-0.378(8)\,\mu_N$$
which is $5$ times bigger than the theoretical value used in \cite{kaz}. The ground state moment, $\mu_g=0.366(6)\,\mu_N$, was revised too \cite{psk}, \cite{dft}, \cite{saf}. So, the computation must be done again, and as we will see, there is some interesting mathematics behind it. To start with, we have the following result.

\begin{main}
Consider a clock line, between a ground state doublet and an isomer doublet, in an electric field gradient with principal axes $x,y,z$ and with arbitrary asymmetry $\eta$.
\begin{enumerate}
\item The nuclear spin acts on the doublets as $I_i=g_i\sigma_i$, with $g_x,g_y,g_z\in\mathbb R$ explicit, and light with magnetic field along the axis $k$ couples the doublets via a multiple of $\sigma_k$.
\item When the magnetic noise is isotropic and fast, the line seen with such light is a Lorentzian, to leading order, with width proportional to the fluorine charge $Q_k=\sum_i(a_i-\varepsilon_{ik}c_i)^2$.
\end{enumerate}
\end{main}

In addition, we will prove a general result about such doublets, valid for any half-integer spin, as follows.

\begin{main}
The signed $g$-factors of any quadrupole doublet, of any half-integer spin, satisfy
$$\frac{3+\eta}{g_x^2}=\frac{3-\eta}{g_y^2}+\frac{2\eta}{g_z^2}$$
when they are nonzero, and the strengths of the $3$ polarizations, for a magnetic dipole transition between $2$ such doublets, are explicit functions of their $g$-factors.
\end{main}

We will prove as well similar results for several spins, motivated by the work of Gaudin \cite{gau}. Getting back to the clock, in the above formula of $Q_k$ the numbers $a_i$ and $c_i$ are the $g$-factors $g_i$ of the $2$ doublets, multiplied by $\mu_e/I_e$ and $\mu_g/I_g$, in units of $\mu_N$, and $\varepsilon_{ik}=1$ for $i=k$, and $\varepsilon_{ik}=-1$ for $i\neq k$. Regarding now the fluorine spins, these will enter via the following result.

\begin{main}
For a thorium nucleus at the center of a cube of a perfect lattice of fluorine spins, of lattice spacing $b$, in zero magnetic field, the full width at half maximum is, to leading order,
$$\Delta\nu=\frac{Q_k\,s}{\pi}\cdot\frac{\mu_0\mu_N^2}{16\pi\hbar b^3}$$
with $s=\int_0^\infty c(t)dt$ being a universal number, depending only on the geometry, and not on the magnetic moment of fluorine.
\end{main}

We will find $s=17.4(4)$, by combining exact lattice sums, simulations of classical spins, and a test on $16$ quantum spins. We will also test our fluorine dynamics, in a strong magnetic field, against old measurements \cite{mhw} on the rare calcium-43 nuclei, which sit at the same place as thorium, with a good agreement. With $\eta=0.57$, as measured for the main clock site, this gives the following widths, for isotropic light, without a definite polarization, where a line is a sum of several Lorentzians, and the width is that of the sum.

\begin{center}
\begin{tabular}{|c|c|c|c|c|c|}
\hline
line&a&b&c&d&e\\
\hline
relative strength&0.185&0.328&0.309&0.148&0.024\\
\hline
fluorine width (Hz)&350&860&650&360&430\\
\hline
\end{tabular}
\end{center}

The line b, which is the strongest one, and the one having the smallest inhomogeneous width, is thus the one where the fluorine spins are felt the most. The reason is simple, and somehow funny: the moments $\mu_e,\mu_g$ of thorium are almost opposite. With almost equal moments, this line would have been basically immune to the fluorine spins.

Next, we will discuss the effect of a strong magnetic field. Here the fluorine spins precess quickly, and the result depends a lot on the direction of the field. The best $2$ directions are as follows.

\begin{main}
In a strong magnetic field, the following happen:
\begin{enumerate}
\item For a field orthogonal to a mirror plane of the thorium site, which contains the main axis $z$ and is a $110$ plane of the crystal, the width of the line {\rm b} drops from $860$ {\rm Hz} to $18$-$45$ {\rm Hz}.
\item For a field along a cubic axis, the field of the $8$ nearest fluorines has no slow component along the magnetic field, due to $3\cos^2\theta-1=0$ at the corners of the cube. If this axis is the main axis $z$, the width of the line {\rm c} drops from $650$ {\rm Hz} to $4$-$19$ {\rm Hz}.
\end{enumerate}
\end{main}

In practice, these $2$ tricks need a good alignment of the crystal. There is however a third trick, which needs no alignment with respect to the thorium site, namely driving the fluorine spins, with a radio frequency field. The result here is as follows.

\begin{main}
In a strong magnetic field, assume that the fluorines are driven by a rotating field, of nutation frequency $\omega_1$, and detuned by $\Delta$.
\begin{enumerate}
\item When the drive is strong, all the fluorine widths get multiplied by $2\cos^2\theta/|3\cos^2\theta-1|$, with $\cot\theta=\Delta/\omega_1$. Thus, the drive narrows the lines precisely when $|\Delta|<\omega_1/2$.
\item At $\Delta=0$ what remains decreases very quickly with $\omega_1$, and with $\omega_1/2\pi=21$ {\rm kHz}, and the field along $001$, $110$ or $111$, all the lines have widths below $4$ {\rm Hz}, to first order in the fluorine field.
\item The spectrum of the fluorine dynamics, at high frequencies without drive, and around the frequency $0$ with drive, is bounded by an explicit exponential, in an integrated form.
\end{enumerate}
\end{main}

The corrections to (2) decrease when the magnetic field $B_0$ increases, and we will compute them too. With a suitable drive they are below $1$ Hz, already at $0.3$ T, for all the lines, and for the field along any of the $3$ principal axes, in a perfect lattice. There is however a trap to be avoided, namely a resonance between the driven fluorines and the thorium nucleus, and we will see how this can be done, by choosing well the field and the drive.

Next, we will discuss the real thorium sites, with their extra fluorines. For the site where the nearest fluorines hop, we have the following result.

\begin{main}
Consider a thorium ion surrounded by $7$ corner fluorines and $3$ interstitial ones, hopping between the $8$ equivalent configurations, with minimal displacements.
\begin{enumerate}
\item The permutations of the $10$ fluorines produced by the hops form the group $A_{10}$.
\item When the hops are fast, the magnetic coupling of each of these $10$ fluorines to the thorium nucleus averages to $0$.
\end{enumerate}
\end{main}

As a consequence, the fluorine width of the corresponding line, which is the unsplit line of thorium-229 in ${\rm CaF}_2$, drops from $1.3$ kHz to about $0.1$ kHz.

At the end, we will go back to the clock itself. With the noise of the fluorines being removed by the drive, what remains is the sensitivity of the lines to the field $B_0$, and the question is as well how to see all this in the experiments, in the presence of the much bigger electric widths. Our results here are as follows.

\begin{main}
Assume that the thorium nucleus is in a perfect fluorine lattice, with $\eta=0.57$.
\begin{enumerate}
\item For the lines {\rm a,c,d,e} there is a quadratic cone of directions for the strong field $B_0$, for which $2$ of the $4$ components of the line do not move with $B_0$, to first order.
\item The quadrupole resonance lines of thorium, inside the ground state or inside the isomer, have fluorine widths given by the same formulas as the clock lines, of $96$-$585$ {\rm Hz}, depending on the line and on the polarization.
\item The echoes remove the static electric widths, and decay with the same rates as those coming from the above fluorine widths.
\end{enumerate}
\end{main}

The resonances in (2) only need radio frequency fields, and no clock laser, and so can be used for testing the fluorine dynamics, and in particular the value of $s$, before the clock lines become narrow enough. We will end with a list of possible experiments.

The paper is organized as follows. In section 1 we study the quadrupole doublets, in section 2 we study the clock lines, in section 3 we discuss the field of the fluorines, when frozen, and in section 4 we discuss its dynamics. In section 5 we compute the widths, in section 6 we discuss the strong magnetic fields, in section 7 we discuss the spectra of the fluorines, and in section 8 we discuss the driven fluorines. In sections 9 and 10 we discuss the real thorium sites, static and hopping, and in section 11 we go back to the clock.

\medskip

{\em Acknowledgements.} We thank GPT 6.3 for 2 careful reports on this paper, which corrected several mistakes, and which contributed a lot to its content. In particular the widths of the whole lines, the second order terms for the driven lines, the exponential bound for the driven fluorines and its constant, the coupling of the components on the cones, the formula for the mixtures of hops, the echoes with pulses along another axis, and the question about the multipoles, that we solve here, come from him.

\section{Quadrupole doublets}

We are interested in a nuclear spin $I$, which is $I=5/2$ for the ground state of thorium-229, and $I=3/2$ for the isomer. We denote by $I_x,I_y,I_z$ the spin matrices, acting on $\mathbb C^{2I+1}$, with its standard basis, formed by the vectors $|m>$, with $m=I,I-1,\ldots,-I$. An electric field gradient, with principal values $V_{xx},V_{yy},V_{zz}$ summing up to $0$, and with asymmetry $\eta=(V_{xx}-V_{yy})/V_{zz}\in[0,1]$, acts on the nucleus via its quadrupole moment $\mathcal Q$, as
$$H=A\left(3I_z^2-I(I+1)+\eta(I_x^2-I_y^2)\right)\quad,\quad A=\frac{e\mathcal QV_{zz}}{4I(2I-1)}$$

For our purposes here, it is convenient to write this Hamiltonian in a more symmetric way, making appear the $3$ principal axes on an equal footing, as follows,
$$H=A\sum_iq_iI_i^2\quad,\quad q=(\eta-1,-\eta-1,2)$$
with the numbers $q_x,q_y,q_z$ summing up to $0$, and being proportional to $V_{xx},V_{yy},V_{zz}$. We will need the quantity $p=\sum_iq_i^2=6+2\eta^2$. We have the following result.

\begin{proposition}
Let $\rho_k=e^{-i\pi I_k}$ be the half turns. In a suitable basis we have
$$\mathbb C^{2I+1}=\mathbb C^2\otimes\mathbb C^{I+1/2}\quad,\quad \rho_k=-i\sigma_k\otimes 1\quad,\quad I_k=\sigma_k\otimes G_k\quad,\quad H=1\otimes h$$
with $G_x,G_y,G_z$ and $h=A\sum_iq_iG_i^2$ being self-adjoint matrices of size $I+1/2$.
\end{proposition}

\begin{proof}
Since $I$ is a half-integer we have $\rho_k^2=-1$, and also $\rho_x\rho_y=\rho_z$, as for the spin $1/2$, where $\rho_k=-i\sigma_k$. Thus the half turns generate a copy of the quaternion group $Q_8$, with $-1$ acting as $-1$. But the group $Q_8$ has a unique irreducible representation with this property, namely the one on $\mathbb C^2$ given by $-i\sigma_k$, and this gives the first $2$ assertions. Next, $I_k$ commutes with $\rho_k$, and anticommutes with the other $2$ half turns, and so $(\sigma_k\otimes 1)I_k$ commutes with all the half turns, and so is of the form $1\otimes G_k$. Finally, we have $I_i^2=1\otimes G_i^2$, and this gives the formula of $H$.
\end{proof}

Thus the energy levels are all doublets, coming from the eigenvectors of $h$, as known since Kramers, and in addition, we have a preferred basis of each doublet, unique up to a phase, where the half turns are the matrices $-i\sigma_k$. By compressing $I_k=\sigma_k\otimes G_k$ we are led to:

\begin{definition}
Given a unit eigenvector $f$ of $h$, the corresponding doublet is $\mathbb C^2\otimes f$, and its signed $g$-factors are the numbers $g_k=<G_kf,f>$, so that we have $I_k=g_k\sigma_k$ on this doublet.
\end{definition}

The word signed is important here. In an arbitrary basis of the doublet the numbers $g_k$ are only defined up to signs, and for a single level these signs do not matter much, but when comparing $2$ levels, as we will do with the clock transition, they do. Here are now the explicit formulas, for our $2$ spins, where $\lambda$ denotes the eigenvalues of $h/A$, which are the energies of the doublets, divided by $A$.

\begin{theorem}
The quadrupole levels and their signed $g$-factors are as follows:
\begin{enumerate}
\item For $I=3/2$ we have $\lambda=\pm\sqrt{9+3\eta^2}$, and $g_i=-\frac12-\frac{3q_i}{2\lambda}$.
\item For $I=5/2$ we have $\lambda^3-14p\lambda-160(1-\eta^2)=0$, and
$$g_i=\frac{3\lambda^2+24q_i\lambda+120q_i^2-30p}{2(3\lambda^2-14p)}$$
at the simple eigenvalues, which is always the case for $\eta\in[0,1]$.
\end{enumerate}
\end{theorem}

\begin{proof}
We first compute $g_z$, by looking at the space where $\rho_z=-i$, which is spanned by the vectors $|m>$ with $m-1/2$ even, and which is the space $e_1\otimes\mathbb C^{I+1/2}$, where $\sigma_z=1$.

(1) Here the basis is $|1/2>,|-3/2>$, and the matrix of $H/A$ is
$$\begin{pmatrix}-3&\sqrt3\,\eta\\ \sqrt3\,\eta&3\end{pmatrix}$$
with eigenvalues as in the statement. The eigenvector for $\lambda$ has weights $\frac{\lambda-3}{2\lambda},\frac{\lambda+3}{2\lambda}$ on the $2$ basis vectors, and so
$$g_z=\frac12\cdot\frac{\lambda-3}{2\lambda}-\frac32\cdot\frac{\lambda+3}{2\lambda}=-\frac12-\frac3\lambda$$
which is the formula in the statement, at $q_z=2$.

(2) Here the basis is $|5/2>,|1/2>,|-3/2>$, and the matrix of $H/A$ is
$$\begin{pmatrix}10&\sqrt{10}\,\eta&0\\ \sqrt{10}\,\eta&-8&3\sqrt2\,\eta\\ 0&3\sqrt2\,\eta&-2\end{pmatrix}$$
with characteristic polynomial $P=\lambda^3-28(3+\eta^2)\lambda-160(1-\eta^2)$. The weights of the eigenvectors are the diagonal minors of $\lambda-H/A$ divided by $P'(\lambda)=3\lambda^2-14p$, namely
$$\frac{(\lambda+8)(\lambda+2)-18\eta^2}{P'(\lambda)}\quad,\quad\frac{(\lambda-10)(\lambda+2)}{P'(\lambda)}\quad,\quad\frac{(\lambda-10)(\lambda+8)-10\eta^2}{P'(\lambda)}$$
and by multiplying by $5/2,1/2,-3/2$ and summing we obtain
$$g_z=\frac{3\lambda^2+48\lambda+300-60\eta^2}{2P'(\lambda)}$$
which is the formula in the statement, at $q_z=2$.

In order to deal now with $g_x,g_y$, consider the rotation of order $3$ permuting cyclically the axes. This rotation permutes cyclically the half turns $\rho_x,\rho_y,\rho_z$ too, as well as the numbers $q_x,q_y,q_z$. Since our formulas of $g_z$ are in terms of $q_z$ and of the symmetric functions of $q_x,q_y,q_z$, namely $p$ and $q_xq_yq_z=2(1-\eta^2)$, and hold for any numbers $q_i$ summing up to $0$, by homogeneity, they hold for $g_x,g_y$ as well. Finally, regarding the last assertion, the entries of our matrix which are next to the diagonal are nonzero for $\eta\neq0$, which makes the eigenvalues simple, and at $\eta=0$ these eigenvalues are $10,-2,-8$.
\end{proof}

As an illustration, at $\eta=0$ the ground state doublets with $m=\pm5/2,\pm3/2,\pm1/2$ have $\lambda=10,-2,-8$, and $(g_x,g_y,g_z)$ equal to $(0,0,5/2)$, $(0,0,-3/2)$, $(3/2,3/2,1/2)$. For the isomer, the doublets with $m=\pm3/2,\pm1/2$ have $\lambda=3,-3$, and $(0,0,-3/2)$, $(-1,-1,1/2)$. Up to signs, such effective $g$-factors are well-known in electron spin resonance \cite{pil}. What matters for us are the signs, with the convention given by the half turns being the same for the ground state and for the isomer. In general, the $3$ doublets of the ground state have the $g$-factors pictured below, as functions of $\eta$.

\begin{center}
\begin{tikzpicture}[yscale=.8]
\foreach \s/\n in {0/{$\lambda_1$ (from $\pm1/2$)},4.9/{$\lambda_2$ (from $\pm3/2$)},9.8/{$\lambda_3$ (from $\pm5/2$)}}
 {\begin{scope}[shift={(\s,0)}]\draw[gray] (0,-2)--(0,2.8); \draw[gray] (3.6,-2)--(3.6,2.8);
 \foreach \y in {-2,-1,0,1,2} {\draw[gray!40] (0,\y)--(3.6,\y); \node[left,gray] at (0,\y) {\tiny $\y$};}
 \node[below] at (0,-2) {\tiny $0$}; \node[below] at (3.6,-2) {\tiny $1$}; \node[below] at (1.8,-2) {\small $\eta$}; \node[above] at (1.8,2.8) {\small \n};\end{scope}}
\draw[blue,thick,shift={(0,0)}] plot[smooth] coordinates {(0.000,1.500) (0.144,1.419) (0.288,1.338) (0.432,1.257) (0.576,1.176) (0.720,1.098) (0.864,1.021) (1.008,0.948) (1.152,0.878) (1.296,0.812) (1.440,0.750) (1.584,0.692) (1.728,0.638) (1.872,0.587) (2.016,0.540) (2.160,0.497) (2.304,0.457) (2.448,0.420) (2.592,0.386) (2.736,0.355) (2.880,0.326) (3.024,0.300) (3.168,0.276) (3.312,0.254) (3.456,0.233) (3.600,0.214)};
\draw[magenta,thick,shift={(0,0)}] plot[smooth] coordinates {(0.000,1.500) (0.144,1.579) (0.288,1.656) (0.432,1.729) (0.576,1.798) (0.720,1.864) (0.864,1.925) (1.008,1.981) (1.152,2.032) (1.296,2.079) (1.440,2.122) (1.584,2.160) (1.728,2.195) (1.872,2.226) (2.016,2.253) (2.160,2.278) (2.304,2.300) (2.448,2.320) (2.592,2.338) (2.736,2.354) (2.880,2.368) (3.024,2.381) (3.168,2.392) (3.312,2.402) (3.456,2.411) (3.600,2.420)};
\draw[brown,thick,shift={(0,0)}] plot[smooth] coordinates {(0.000,0.500) (0.144,0.499) (0.288,0.494) (0.432,0.487) (0.576,0.477) (0.720,0.465) (0.864,0.451) (1.008,0.435) (1.152,0.419) (1.296,0.401) (1.440,0.383) (1.584,0.364) (1.728,0.346) (1.872,0.327) (2.016,0.309) (2.160,0.292) (2.304,0.275) (2.448,0.258) (2.592,0.242) (2.736,0.227) (2.880,0.213) (3.024,0.199) (3.168,0.186) (3.312,0.174) (3.456,0.163) (3.600,0.152)};
\draw[blue,thick,shift={(4.9,0)}] plot[smooth] coordinates {(0.000,0.000) (0.144,0.080) (0.288,0.161) (0.432,0.241) (0.576,0.319) (0.720,0.395) (0.864,0.468) (1.008,0.537) (1.152,0.602) (1.296,0.662) (1.440,0.718) (1.584,0.770) (1.728,0.816) (1.872,0.859) (2.016,0.896) (2.160,0.930) (2.304,0.959) (2.448,0.985) (2.592,1.006) (2.736,1.025) (2.880,1.040) (3.024,1.052) (3.168,1.060) (3.312,1.067) (3.456,1.070) (3.600,1.071)};
\draw[magenta,thick,shift={(4.9,0)}] plot[smooth] coordinates {(0.000,-0.000) (0.144,-0.079) (0.288,-0.157) (0.432,-0.232) (0.576,-0.303) (0.720,-0.371) (0.864,-0.435) (1.008,-0.495) (1.152,-0.550) (1.296,-0.602) (1.440,-0.649) (1.584,-0.693) (1.728,-0.734) (1.872,-0.771) (2.016,-0.806) (2.160,-0.838) (2.304,-0.868) (2.448,-0.896) (2.592,-0.922) (2.736,-0.947) (2.880,-0.970) (3.024,-0.992) (3.168,-1.013) (3.312,-1.033) (3.456,-1.053) (3.600,-1.071)};
\draw[brown,thick,shift={(4.9,0)}] plot[smooth] coordinates {(0.000,-1.500) (0.144,-1.498) (0.288,-1.494) (0.432,-1.486) (0.576,-1.475) (0.720,-1.462) (0.864,-1.447) (1.008,-1.430) (1.152,-1.412) (1.296,-1.393) (1.440,-1.372) (1.584,-1.351) (1.728,-1.330) (1.872,-1.309) (2.016,-1.288) (2.160,-1.267) (2.304,-1.246) (2.448,-1.225) (2.592,-1.205) (2.736,-1.185) (2.880,-1.166) (3.024,-1.146) (3.168,-1.127) (3.312,-1.108) (3.456,-1.090) (3.600,-1.071)};
\draw[blue,thick,shift={(9.8,0)}] plot[smooth] coordinates {(0.000,-0.000) (0.144,0.000) (0.288,0.001) (0.432,0.003) (0.576,0.005) (0.720,0.008) (0.864,0.011) (1.008,0.015) (1.152,0.020) (1.296,0.025) (1.440,0.032) (1.584,0.038) (1.728,0.046) (1.872,0.054) (2.016,0.063) (2.160,0.073) (2.304,0.084) (2.448,0.095) (2.592,0.107) (2.736,0.120) (2.880,0.134) (3.024,0.148) (3.168,0.164) (3.312,0.180) (3.456,0.197) (3.600,0.214)};
\draw[magenta,thick,shift={(9.8,0)}] plot[smooth] coordinates {(0.000,-0.000) (0.144,0.000) (0.288,0.001) (0.432,0.003) (0.576,0.005) (0.720,0.007) (0.864,0.010) (1.008,0.014) (1.152,0.018) (1.296,0.023) (1.440,0.028) (1.584,0.033) (1.728,0.039) (1.872,0.046) (2.016,0.053) (2.160,0.060) (2.304,0.068) (2.448,0.076) (2.592,0.084) (2.736,0.093) (2.880,0.102) (3.024,0.111) (3.168,0.121) (3.312,0.131) (3.456,0.141) (3.600,0.152)};
\draw[brown,thick,shift={(9.8,0)}] plot[smooth] coordinates {(0.000,2.500) (0.144,2.500) (0.288,2.500) (0.432,2.499) (0.576,2.498) (0.720,2.497) (0.864,2.496) (1.008,2.495) (1.152,2.493) (1.296,2.492) (1.440,2.490) (1.584,2.487) (1.728,2.485) (1.872,2.482) (2.016,2.479) (2.160,2.475) (2.304,2.471) (2.448,2.467) (2.592,2.463) (2.736,2.458) (2.880,2.453) (3.024,2.447) (3.168,2.441) (3.312,2.434) (3.456,2.427) (3.600,2.420)};
\node[brown] at (1,.15) {\small $z$}; \node[blue] at (2.4,1.2) {\small $x$}; \node[magenta] at (1.2,2.35) {\small $y$};
\node[brown] at (6.2,-1.75) {\small $z$}; \node[blue] at (6.3,1.1) {\small $x$}; \node[magenta] at (6.3,-.35) {\small $y$};
\node[brown] at (11.6,2.15) {\small $z$}; \node[magenta!60!blue] at (11.6,.35) {\small $x,y$};
\end{tikzpicture}
\end{center}

Here is a useful consequence of the above formulas, regarding the sensitivity of a doublet to a magnetic field of unknown direction.

\begin{proposition}
The quantity $|g|^2=g_x^2+g_y^2+g_z^2$ is given by $|g|^2=9/4$ for both the isomer doublets, for any $\eta$, and for the ground state doublets is given by
$$|g|^2=\frac{27(9\lambda^4-84p\lambda^2+100p^2)}{4(3\lambda^2-14p)^2}$$
so that at $\eta=0$, the values for $m=\pm5/2,\pm3/2,\pm1/2$ are $25/4,9/4,19/4$.
\end{proposition}

\begin{proof}
For $I=3/2$ we have, by using $\sum_iq_i=0$ and $\lambda^2=3p/2$, the following computation:
$$|g|^2=\frac34+\frac{9p}{4\lambda^2}=\frac34+\frac32=\frac94$$

For $I=5/2$ we use $\sum_iq_i=0$, $\sum_iq_i^2=p$, $\sum_iq_i^3=3q_xq_yq_z$, $\sum_iq_i^4=p^2/2$, along with the equation of $\lambda$, which reads $80q_xq_yq_z=\lambda^3-14p\lambda$. With $u=3\lambda^2/2-15p$ we obtain
\begin{eqnarray*}
\sum_i(u+12q_i\lambda+60q_i^2)^2
&=&3u^2+144p\lambda^2+1800p^2+120up+4320\lambda q_xq_yq_z\\
&=&\frac{243}{4}\lambda^4-567p\lambda^2+675p^2
\end{eqnarray*}
and by dividing by $(3\lambda^2-14p)^2$ we get the formula in the statement.
\end{proof}

All the above formulas were checked numerically, with the program {\tt formulas.py}, based on the program {\tt doublets.py}, which diagonalizes $H$ and computes the preferred bases.

There is one more relation between the $3$ numbers $g_x,g_y,g_z$, which is less obvious, and which holds in fact for any half-integer spin, as follows.

\begin{theorem}
Let $I$ be any half-integer spin, with Hamiltonian $H=A\sum_iq_iI_i^2$ as above, and with $0<\eta<1$. Then the signed $g$-factors of any of the quadrupole doublets satisfy
$$\frac{3+\eta}{g_x^2}=\frac{3-\eta}{g_y^2}+\frac{2\eta}{g_z^2}$$
provided that they are nonzero, as is always the case for thorium-229.
\end{theorem}

\begin{proof}
We can assume $A=1$. The idea is that of looking at $H$ from a certain complex direction. Consider a vector $N\in\mathbb C^3$ satisfying the following conditions:
$$N_x^2=q_y-q_z=-3-\eta\quad,\quad N_y^2=q_z-q_x=3-\eta\quad,\quad N_z^2=q_x-q_y=2\eta$$

We have then $\sum_iN_i^2=0$ and $\sum_iq_iN_i^2=0$. By the first condition, $I_+=\sum_iN_iI_i$ is the raising operator of a system of operators $I_+,I_0,I_-$, obtained from the usual one by a complex rotation, and a rescaling. By the second condition, when writing $H$ in terms of these operators, there is no $I_-^2$ term:
$$H=\alpha I_+^2+\beta(I_+I_0+I_0I_+)+\gamma I_0^2+\gamma'(I_+I_-+I_-I_+)+\delta(I_-I_0+I_0I_-)$$

Let $v_m$ be the eigenvectors of $I_0$. Only the last term lowers $m$, and it maps $v_m$ to $\delta(2m-1)I_-v_m$, which vanishes at $m=1/2$. Thus $H$ leaves invariant the space $U=span(v_m|m\geq1/2)$.

Consider now the bilinear form $(\,,)$ on $\mathbb C^{2I+1}$, unique up to a scalar, satisfying $(I_ix,y)=-(x,I_iy)$. With respect to it $H$ is symmetric, so the various doublets are orthogonal to each other, and we have $(v_m,v_n)=0$ for $m+n\neq0$. In particular $U$ is its own orthogonal, and so the action of $H$ on the quotient by $U$ is the transpose of its action on $U$. Now the eigenvalues of $H$ are all of multiplicity $2$, by using tridiagonal matrices, as in the proof of Theorem 1.3. Thus, each of them appears once on $U$, and so each doublet contains a nonzero vector $d\in U$.

Let us compute the numbers $(d,I_id)$. Since $d$ only has components with $m\geq1/2$, only the $I_-$ component of $I_i$ contributes, and this component is proportional to $N_i$. On the other hand, $I_i$ acts on our doublet as $g_i\sigma_i$, up to terms in the other doublets, which are orthogonal to $d$, and the form on the doublet, being invariant under the half turns, is a multiple of $[x,y]=x_1y_2-x_2y_1$. We conclude that we have, with $\rho$ not depending on $i$:
$$g_ib_i=\rho N_i\quad,\quad b_i=[d,\sigma_id]$$

But with $d=(x,y)$ the vector $b$ is $(x^2-y^2,i(x^2+y^2),-2xy)$, which is nonzero, and satisfies $\sum_ib_i^2=0$. Since the numbers $g_i$ are nonzero, we have $\rho\neq0$, and so $\sum_iN_i^2/g_i^2=0$, as claimed.
\end{proof}

As an example, at $\eta=0.57$ for the isomer doublet coming from $\pm1/2$ we have $g_x=-0.703$, $g_y=-1.246$, $g_z=0.450$, and both the sides of the above equality are equal to $7.2$. In practice, this relation means that the splittings of a single doublet, in magnetic fields along the $3$ axes, determine the asymmetry $\eta$, with no need of knowing the nuclear moment. We do not know if this relation appears somewhere in the vast literature on the effective $g$-factors. Mathematically, $H$ is the quantum Euler top, which corresponds to the Lam\'e equation \cite{gve}, and the above space $U$ is something quite natural, from this point of view.

Let us discuss now the case of several spins. When the sum of the spins is half-integer, and the couplings are along $3$ common axes, the half turns of all the spins generate as before a copy of $Q_8$, and so the levels are again doublets, with each spin having now its own signed $g$-factors. As a first result, the above method applies to a spin $1/2$ coupled to an integer spin, as for instance in the case of a paramagnetic center, with electron spin $1/2$, and with a nucleus of spin $1$.

\begin{theorem}
Consider a spin $1/2$, denoted $s$, and an integer spin $I\geq1$, with Hamiltonian
$$H=\sum_iJ_is_iI_i$$
with the numbers $J_i^2$ being distinct and nonzero. On any doublet, coming from an eigenvalue of multiplicity $2$, we have $s_i=h_i\sigma_i$ and $I_i=g_i\sigma_i$, and if the numbers $g_i$ are nonzero, they satisfy
$$\frac{J_y^2-J_z^2}{g_x^2}+\frac{J_z^2-J_x^2}{g_y^2}+\frac{J_x^2-J_y^2}{g_z^2}=0$$
and we have $h_i=\kappa J_ig_i$, with $\kappa$ not depending on $i$.
\end{theorem}

\begin{proof}
We follow the proof of Theorem 1.5, with $N_x^2=J_y^2-J_z^2$, $N_y^2=J_z^2-J_x^2$, $N_z^2=J_x^2-J_y^2$. We have then $\sum_iN_i^2=\sum_iJ_i^2N_i^2=0$. As before, we set $I_+=\sum_iN_iI_i$, and we use the corresponding operators $I_0,I_-$, and the eigenvectors $v_m$ of $I_0$, with $m$ being now an integer. Since the $I_-$ component of $I_i$ is proportional to $N_i$, the part of $H$ which lowers $m$ is a multiple of $S\otimes I_-$, with:
$$S=\sum_iJ_iN_is_i\quad,\quad S^2=\frac14\sum_iJ_i^2N_i^2=0$$

Thus $S$ is nilpotent, and its kernel and its image are both equal to $\mathbb C\chi$, for a certain vector $\chi\in\mathbb C^2$. Consider now the following space, having half of the total dimension:
$$U=\mathbb C(\chi\otimes v_0)\oplus span(\xi\otimes v_m|\xi\in\mathbb C^2,m\geq1)$$

This space is invariant under $H$. Indeed, when going from $m=1$ to $m=0$ we land in the image of $S$, we cannot go further down, because $S\chi=0$, and we have $I_0v_0=0$.

With respect to the product of the bilinear forms of the $2$ spins, $U$ is its own orthogonal, because of $[\chi,\chi]=0$, and so each doublet contains a nonzero vector $d\in U$, as before. Regarding the numbers $(d,I_id)$, only the $I_-$ component contributes, because the $I_0$ component could only contribute via $v_0$, where it vanishes, and so these numbers are proportional to $N_i$. As for the numbers $(d,s_id)$, these only come from the component $\chi\otimes v_0$, and so are proportional to $[\chi,\sigma_i\chi]$, and so to $J_iN_i$, by definition of $\chi$. We conclude that, with $b_i=[d,\sigma_id]$, we have
$$g_ib_i=\rho N_i\quad,\quad h_ib_i=\rho'J_iN_i$$
and by using $\sum_ib_i^2=0$, and by dividing, we obtain the formulas in the statement.
\end{proof}

For $3$ spins $1/2$ we have a result too, of a different nature, which does not need any condition on the couplings, except for the fact that these must be along the same $3$ axes. This applies for instance to $3$ fluorine nuclei which are on the same line, interacting via their dipolar forces.

\begin{theorem}
Consider $3$ spins $1/2$, with Hamiltonian of the following type, with arbitrary numbers $J_i^{rs}$:
$$H=\sum_{r<s}\sum_iJ_i^{rs}s_i^rs_i^s$$
On any doublet, coming from an eigenvalue of multiplicity $2$, we have $s_i^r=g_i^r\sigma_i$, and the numbers $(g_i^r)^2-(g_i^s)^2$ do not depend on $i$, for any $2$ spins $r,s$.
\end{theorem}

\begin{proof}
For $d\in\mathbb C^2\otimes\mathbb C^2\otimes\mathbb C^2$, consider the quantity $\sum_i(d,\sigma_i^rd)^2$, with respect to the product of the $3$ bilinear forms. This is, up to a scalar, the hyperdeterminant of Cayley \cite{cay}, which is symmetric in the $3$ spins, a fact which is well-known in the context of the entanglement of $3$ spins \cite{ckw}. Thus this quantity does not depend on $r$. Now with $d$ belonging to our doublet, and with $b_i=[d,\sigma_id]$ as before, this gives the following equality, for any $2$ of our spins:
$$\sum_i\left((g_i^r)^2-(g_i^s)^2\right)b_i^2=0$$

But with $d=(x,y)$ the vector $(b_i^2)$ is $((x^2-y^2)^2,-(x^2+y^2)^2,4x^2y^2)$, and when $x,y$ vary, these vectors span the space of vectors having sum $0$. Thus the numbers $(g_i^r)^2-(g_i^s)^2$ are equal, as claimed.
\end{proof}

All these formulas were checked numerically, with the program {\tt severalspins.py}, for random couplings, and for $I\leq4$ in the case of Theorem 1.6. In general now, the natural framework is that of the elliptic model of Gaudin \cite{gau}, where the couplings $J_i$ are given by elliptic functions. Our Hamiltonian $H=A\sum_iq_iI_i^2$ is the one-spin case of this model, and the coupling in Theorem 1.6 is the $2$-spin case, when one of the spins is $1/2$. This suggests the following question.

\begin{question}
What are the relations satisfied by the $g$-factors of the doublets, for the elliptic model of Gaudin, with arbitrary spins, having half-integer sum?
\end{question}

In the cases of Theorem 1.6 and Theorem 1.7 the vectors $((g_i^r)^2)$, $((g_i^s)^2)$ and $(1)$ are linearly dependent. With the above program, we have found that this is no longer the case for the spins $1,3/2$, or for the spins $1/2,1/2,3/2$, or for the spins $1/2,1,1$. Thus, if there are relations in general, these must be more complicated, and probably involve several vectors of type $d$, one for each spin.

\section{Clock lines and Pauli channels}

Let us discuss now the clock transition. This is a magnetic dipole transition, the light acting via its magnetic field, and we denote by $T_x,T_y,T_z$ the corresponding transition matrices, from $\mathbb C^6$ to $\mathbb C^4$, which are the components of a vector operator, unique up to a scalar. We have $3$ ground state doublets and $2$ isomer doublets, and so $6$ lines, of which the weakest one vanishes at $\eta=0$, and the other $5$ are usually denoted a,b,c,d,e, in order of increasing frequency, for $V_{zz}>0$, and for the values of $\eta$ of interest.

\begin{center}
\begin{tikzpicture}[xscale=1.05,yscale=.78]
\foreach \y/\n in {-2.25/{$\lambda_1$},-.29/{$\lambda_2$},2.55/{$\lambda_3$}} {\draw[very thick,blue] (0,\y*.33)--(10.6,\y*.33); \node[left] at (0,\y*.33) {\small \n};}
\foreach \y in {-.79,.79} \draw[very thick,brown] (0,4+\y*.64)--(10.6,4+\y*.64);
\node[right,blue] at (10.7,0) {\small ground}; \node[right,brown] at (10.7,4) {\small isomer};
\foreach \x/\g/\e/\n/\w in {1/-.29/-.79/a/1.9,3/2.55/.79/b/3.3,5/-2.25/-.79/c/3.1,7/-.29/.79/d/1.5,9/-2.25/.79/e/.5}
 {\draw[->,magenta,line width=\w pt] (\x,\g*.33)--(\x,3.95+\e*.64); \node[right] at (\x+.06,1.9) {\small \n};}
\end{tikzpicture}
\end{center}

In this picture, which is for $V_{zz}>0$ and $\eta=0.57$, and is not to scale, the thickness of the arrows is proportional to the strength of the lines. The distance between the ground state and the isomer is in reality millions of times bigger than the splittings. Our first result about these lines, which is something very simple, is as follows.

\begin{theorem}
In the preferred bases of the $2$ doublets, the transition matrix $T_k$ is a multiple of $\sigma_k$. Thus, light with magnetic field along the principal axis $k$ creates the coherence $\sigma_k$, and nothing else.
\end{theorem}

\begin{proof}
Since $T_x,T_y,T_z$ are the components of a vector operator, we have $\rho_jT_k\rho_j^{-1}=\pm T_k$, with $+$ for $j=k$, and $-$ for $j\neq k$. By using now Proposition 1.1, for the ground state and for the isomer, we conclude as there that $T_k=\sigma_k\otimes t_k$, with $t_k$ being a certain $2\times3$ matrix. Thus, when compressing to doublets $\mathbb C^2\otimes f_g$ and $\mathbb C^2\otimes f_e$ we obtain a multiple of $\sigma_k$.
\end{proof}

So, a clock line is formed by $4$ coherences, or channels, namely $\sigma_x,\sigma_y,\sigma_z$, seen by the $3$ polarizations of the light, and $\sigma_0=1$, which is dark. Let us put now the nucleus in a magnetic field $B$, much weaker than the quadrupole splitting. By Definition 1.2 the magnetic energy $-\mu<B,I>/I$ is given on our $2$ doublets by the following matrices,
$$H_e=-\mu_N\sum_ia_iB_i\sigma_i\quad,\quad H_g=-\mu_N\sum_ic_iB_i\sigma_i$$
where the numbers $a_i,c_i$ are as follows, with $g_i^e,g_i^g$ being the signed $g$-factors of the $2$ doublets:
$$a_i=\frac{2\mu_e}{3\mu_N}\,g_i^e\quad,\quad c_i=\frac{2\mu_g}{5\mu_N}\,g_i^g$$

A coherence between the doublets is a $2\times2$ matrix $M$, which evolves via the following equation, and the signal seen with light along $k$ is the normalized trace $S_k(t)=\frac12Tr(\sigma_kM(t))$, averaged over the field, with initial condition $M(0)=\sigma_k$:
$$\frac{dM}{dt}=-\frac i\hbar(H_eM-MH_g)$$

We are led in this way to the following definition.

\begin{definition}
The fluorine charges of a clock line are the numbers
$$Q_k=\sum_i(a_i-\varepsilon_{ik}c_i)^2\quad,\quad Q_0=\sum_i(a_i-c_i)^2$$
with $k=x,y,z$, and with $\varepsilon_{ik}=1$ for $i=k$, and $\varepsilon_{ik}=-1$ for $i\neq k$.
\end{definition}

Observe that we have $\sigma_k\sigma_i\sigma_k=\varepsilon_{ik}\sigma_i$, so that $\varepsilon_{ik}c_i$ are the magnetic parameters of the ground doublet, seen through the channel $k$. Observe also the sum rule
$$Q_0+Q_x+Q_y+Q_z=4\sum_i(a_i^2+c_i^2)$$
coming from $\sum_k\varepsilon_{ik}=0$, with the convention $\varepsilon_{i0}=1$, which tells us that the average charge of the $4$ channels only depends on the quantities $|g|^2$ computed before. In practice, the signs of $g$-factors only matter when distributing this total charge between the $4$ channels.

The fluorine charges control both the extreme regimes of the field. We first have:

\begin{theorem}
When the field $B$ is frozen, and random, the signal of the channel $k$ is
$$S_k(t)=E\left(\frac{1+\cos\theta}{2}\cos\big((|A|-|C|)t\big)+\frac{1-\cos\theta}{2}\cos\big((|A|+|C|)t\big)\right)$$
with $A_i=\mu_Na_iB_i/\hbar$ and $C_i=\mu_N\varepsilon_{ik}c_iB_i/\hbar$, and with $\theta$ being the angle between $A,C$. If $B$ is isotropic, with $E(B_iB_j)=\delta_{ij}\beta^2$, the second moment of the line is $(\mu_N\beta/\hbar)^2Q_k$.
\end{theorem}

\begin{proof}
With $M(0)=\sigma_k$, the solution of the evolution equation is $M(t)=e^{-itH_e/\hbar}\sigma_ke^{itH_g/\hbar}$, and so by conjugating by $\sigma_k$ we obtain
$$S_k(t)=E\left(\frac12Tr\left(e^{i<A,\sigma>t}e^{-i<C,\sigma>t}\right)\right)=E\left(\cos|A|t\cos|C|t+\cos\theta\sin|A|t\sin|C|t\right)$$
which gives the formula in the statement. Regarding now the second moment, this is the average of the following quantity, with respect to the field:
$$\frac{1+\cos\theta}{2}(|A|-|C|)^2+\frac{1-\cos\theta}{2}(|A|+|C|)^2=|A|^2+|C|^2-2|A||C|\cos\theta=|A-C|^2$$
But this average is $(\mu_N/\hbar)^2\sum_i(a_i-\varepsilon_{ik}c_i)^2\beta^2$, as claimed.
\end{proof}

In the opposite regime, where the field fluctuates quickly, we have the following result.

\begin{theorem}
Assume that the field $B(t)$ is stationary, with mean $0$, isotropic, in the sense that we have $E(B_i(t)B_j(0))=\delta_{ij}\beta(t)$, and with short memory. Then to second order in the field, and for times much bigger than the memory of the field, the $4$ channels do not mix, and decay exponentially, with rates
$$R_k=\left(\frac{\mu_N}{\hbar}\right)^2Q_k\int_0^\infty\beta(t)dt$$
so that the line seen with light along $k$ is a Lorentzian, of full width at half maximum $R_k/\pi$.
\end{theorem}

\begin{proof}
This is the standard motional narrowing computation, going back to \cite{awe}, \cite{kto}. To second order in the field, the average of $M$ satisfies the following equation, with $S=\int_0^\infty\beta(t)dt$:
$$\frac{dM}{dt}=-\left(\frac{\mu_N}{\hbar}\right)^2S\sum_i\left((a_i^2+c_i^2)M-2a_ic_i\sigma_iM\sigma_i\right)$$
But at $M=\sigma_k$ we have $\sigma_iM\sigma_i=\varepsilon_{ik}M$, and so the sum is $\sum_i(a_i^2+c_i^2-2\varepsilon_{ik}a_ic_i)M=Q_kM$. Here by short memory we mean that the field forgets everything about its past after a certain time $\tau$, and not only that $\beta(t)$ decreases. In precise terms, this is a statement about the limit where the field is multiplied by $\varepsilon\to0$, and the time by $\varepsilon^{-2}$. The terms of odd order vanish when the laws of $B$ and $-B$ are the same, as is the case for our spins, and so the corrections are expected to be smaller by a factor of order $R_k\tau$. We will test them in section 5.
\end{proof}

Let us record the values of the charges. At $\eta=0$ everything is explicit, with the channels $x,y$ being the same. In terms of $\alpha=2\mu_e/3\mu_N=-0.2520$ and $\gamma=2\mu_g/5\mu_N=0.1464$ we have for instance the following formula for the line b, corresponding to $\pm5/2\to\pm3/2$, 
$$Q_x=Q_y=\left(\frac32\alpha-\frac52\gamma\right)^2=\left(\frac{\mu_e-\mu_g}{\mu_N}\right)^2=0.554$$
and $Q_z=Q_0=(\mu_e+\mu_g)^2/\mu_N^2=0.0001$, with no light seeing this latter value, since the transition at $\eta=0$ is purely transverse. In general now, at $\eta=0.57$, we have:

\begin{center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|}
\hline
line&strength&share $x$&share $y$&share $z$&$Q_x$&$Q_y$&$Q_z$&$Q_0$\\
\hline
a&0.185&0.25&0.71&0.04&0.130&0.375&0.139&0.195\\
\hline
b&0.328&0.47&0.53&0.0006&0.537&0.542&0.010&0.009\\
\hline
c&0.309&0.36&0.03&0.61&0.431&0.070&0.506&0.035\\
\hline
d&0.148&0.07&0.04&0.89&0.068&0.078&0.382&0.312\\
\hline
e&0.024&0.47&0.42&0.11&0.240&0.346&0.198&0.257\\
\hline
\end{tabular}
\end{center}

Here the strengths are normalized such that the sum over all the $6$ lines is $1$, and the shares are those of the $3$ polarizations in the given line. We can see that the charges vary a lot, and that the lines b,c,d have each a weak polarization, or $2$ of them, for which the fluorine spins are not felt much.

As a comparison, with the moments $\mu_e=-0.076\,\mu_N$ and $\mu_g=0.45\,\mu_N$ available at that time, and at $\eta=0$, our charges for the lines b and a, and for the average of channels $z,0$ for the line d, are proportional to $251,84,109$, and the rates in \cite{kaz} are $251,84,108$. For the line c, with $\pm1/2\to\pm1/2$, we obtain $149$ when averaging the channels $z,0$, and the rate in \cite{kaz} is $150$. This averaging corresponds to following separately each of the $2$ coherences $|m><m'|$ and $|-m><-m'|$, whereas light sees their sum or difference, with the field of the fluorines transferring one into another.

Finally, let us discuss the case where there is no electric field gradient at all. This is relevant for the other main thorium site in ${\rm CaF}_2$, where the gradient is averaged to $0$ by the motion of the fluorines \cite{the}, at room temperature, so that there is a single line.

\begin{proposition}
In the absence of an electric field gradient, and with the magnetic field being as in Theorem 2.4, the line is a Lorentzian, with the fluorine charge being
$$Q=\frac{15}{4}\alpha^2+\frac{35}{4}\gamma^2-\frac{21}{2}\alpha\gamma$$
where $\alpha=2\mu_e/3\mu_N$ and $\gamma=2\mu_g/5\mu_N$. Numerically, $Q=0.81(3)$.
\end{proposition}

\begin{proof}
The equation in the proof of Theorem 2.4 becomes here, with $I^e,I^g$ being the spins:
$$\frac{dM}{dt}=-\left(\frac{\mu_N}{\hbar}\right)^2S\left(\alpha^2I_e(I_e+1)M+\gamma^2I_g(I_g+1)M-2\alpha\gamma\sum_iI^e_iMI^g_i\right)$$

We have $2\sum_iI^e_iMI^g_i=\left(I_e(I_e+1)+I_g(I_g+1)-K(K+1)\right)M$ for the coherences $M$ transforming under rotations as a spin $K$, and for a magnetic dipole transition we have $K=1$. Thus the last term is $(15/4+35/4-2)\alpha\gamma=21\alpha\gamma/2$, as claimed.
\end{proof}

We conclude that the unsplit line is more sensitive to the fluorine spins than all the quadrupole lines. Again, this comes from the fact that $\mu_e,\mu_g$ have opposite signs.

As a last topic, let us discuss the shares of the $3$ polarizations, which were computed numerically in the above table. Quite remarkably, these shares do not need any further computation with the transition matrices, because they are determined by the $g$-factors of the $2$ doublets. This is a consequence of Theorem 1.5, or rather of its proof, and the precise result is as follows.

\begin{theorem}
For any clock line, with $0<\eta<1$, the strengths of the $3$ polarizations are proportional to the numbers
$$(a_xc_x)^2(a_yc_z+a_zc_y)^2\quad,\quad(a_yc_y)^2(a_zc_x+a_xc_z)^2\quad,\quad(a_zc_z)^2(a_xc_y+a_yc_x)^2$$
and the same holds for the magnetic dipole transitions between any $2$ quadrupole doublets, of any half-integer spins, having the same axes and the same $\eta$, when the $g$-factors are nonzero.
\end{theorem}

\begin{proof}
By Theorem 2.1 the transition matrices are $T_i=\tau_i\sigma_i$, and we must compute the numbers $\tau_i$, up to a scalar. We use the vectors $d,d'$ from the proof of Theorem 1.5, for the $2$ doublets, which correspond to the same $N$. Since a vector operator changes $m$ by at most $1$, we obtain as there that $(d',T_id)$ is proportional to $N_i$. Thus, with $b_i=[d,\sigma_id]$, $b_i'=[d',\sigma_id']$, $\beta_i=[d',\sigma_id]$, the vectors $(c_ib_i)$, $(a_ib'_i)$, $(\tau_i\beta_i)$ are all proportional to $N$. Now observe that we have, by direct computation, with $i,j,k$ being $x,y,z$, up to a cyclic permutation:
$$b_jb_k'-b_kb_j'=2i[d',d]\beta_i$$

Assuming first $[d',d]\neq0$, this gives the following formula, up to a scalar not depending on $i$:
$$\beta_i\sim N_jN_k\left(\frac{1}{c_ja_k}-\frac{1}{c_ka_j}\right)$$

On the other hand, by Theorem 1.5 the vector $(N_i^2)$ is orthogonal to both the vectors $(1/a_i^2)$ and $(1/c_i^2)$, and so is generically proportional to their vector product:
$$N_i^2\sim\frac{1}{a_j^2c_k^2}-\frac{1}{a_k^2c_j^2}$$

By dividing, we obtain the following formula, again up to a scalar:
$$\tau_i\sim\frac{N_i}{\beta_i}\sim\frac{N_i^2}{N_iN_jN_k}\left(\frac{1}{c_ja_k}-\frac{1}{c_ka_j}\right)^{-1}\sim\frac{1}{a_jc_k}+\frac{1}{a_kc_j}\sim a_ic_i(a_jc_k+a_kc_j)$$

Finally, when $d,d'$ are proportional, so are the vectors $b,b',\beta$, and so the vectors $a,c,\tau$, and the formula holds too. The remaining cases follow by continuity.
\end{proof}

As an example, for the line a the vectors $(a_i)$ and $(c_i)$ are as follows,
$$a=(0.177,0.314,-0.113)\quad,\quad c=(0.133,-0.119,-0.188)$$
and the above formula gives the shares $0.25,0.71,0.04$, as in the table. The same proof works for the couplings in Theorem 1.6, with the matrix elements of $I_i$ being given by the above formula, in terms of the $g$-factors of $I$, and with those of $s_i$ being obtained by multiplying by $J_i$. Theorem 1.5 and Theorem 2.6 were checked numerically, with the program {\tt gfactors.py}, for $180$ pairs of doublets, of spins up to $9/2$, and for thorium we have as well an exact verification, by computer algebra, based on the formulas in Theorem 1.3, with the program {\tt identity.py}.

\section{The field of frozen fluorines}

We discuss now the magnetic field created by the fluorine spins. In ${\rm CaF}_2$ the fluorine atoms form a simple cubic lattice, of spacing $b=a/2=2.7315$ \AA, and the calcium atoms occupy half of the centers of the cubes. We take such a center as origin, so that the fluorine positions are the vectors $br$, with $r\in\mathbb Z^3+(\frac12,\frac12,\frac12)$. The field at the origin is given by
$$B=\frac{\mu_0\mu_F}{4\pi b^3}\sum_rK_r\sigma^r\quad,\quad K_r=\frac{1}{|r|^3}\left(\frac{3rr^t}{|r|^2}-1\right)$$
with $\mu_F=2.629\,\mu_N$, and with $\sigma^r=(\sigma^r_x,\sigma^r_y,\sigma^r_z)$ being the Pauli matrices of the spin at $r$. The prefactor equals $0.652$ G. At the temperatures of interest, which are of $4$ K or more, the energy of a fluorine spin is much smaller than the thermal energy. Thus the density matrix of the spins is a multiple of the identity, and we have the following result.

\begin{proposition}
The field of the fluorines has mean $0$, and covariance
$$<B_iB_j>=\delta_{ij}\left(\frac{\mu_0\mu_F}{4\pi b^3}\right)^2c_0\quad,\quad c_0=2\sum_r\frac{1}{|r|^6}=41.2876$$
with the $8$ nearest neighbors contributing $512/27\simeq18.963$ to the sum, out of $20.6438$.
\end{proposition}

\begin{proof}
We have $<\sigma^r_i\sigma^s_j>=\delta_{rs}\delta_{ij}$, and so the covariance matrix is given by $\sum_rK_rK_r^t$, up to the prefactor. This matrix commutes with the symmetries of the cube, so is scalar, and since $K_r$ has eigenvalues $2,-1,-1$ divided by $|r|^3$, its trace is $6\sum_r|r|^{-6}$. This gives the formula in the statement, and the nearest neighbors, which are at $|r|^2=3/4$, contribute $8\cdot64/27$.
\end{proof}

Thus the field has a typical size of $0.652\sqrt{41.29}=4.19$ G, along each axis, with $92\%$ of its variance coming from the $8$ fluorine atoms of the cube. Let us look now at the law of this field, along a given axis $n$. The operators $<K_rn,\sigma^r>$ commute, for various $r$, and have eigenvalues $\pm|K_rn|$, and we are led to the following result.

\begin{theorem}
The law of the field of the fluorines along a unit vector $n$ is, up to the prefactor, the law of the random sum
$$X_n=\sum_r\pm\frac{1}{|r|^3}\sqrt{1+\frac{3<r,n>^2}{|r|^2}}$$
with independent signs, which is an infinite Bernoulli convolution. This law has variance $41.29$, unbounded support, and excess kurtosis $-0.21,-0.26,-0.28$ for $n$ along $001,110,111$.
\end{theorem}

\begin{proof}
The operators $<K_rn,\sigma^r>$ being independent, we have a random sum as in the statement. We have $|K_rn|^2=|r|^{-6}(1+3<r,n>^2/|r|^2)$, by using $K_r^2=|r|^{-6}(1+3rr^t/|r|^2)$, and this gives the first assertion. The random sum converges, since the sum of the squares is finite, and its variance is $41.29$, by Proposition 3.1. Since $\sum_r|r|^{-3}=\infty$, its support is unbounded. Finally, the fourth cumulant of a random sign being $-2$, the excess kurtosis is $-2\sum_r|K_rn|^4/(\sum_r|K_rn|^2)^2$, which is computed numerically, with the program {\tt bernoulli.py}.
\end{proof}

Along the axis $001$ the $8$ nearest neighbors have all the same weight, $|K_rn|=\sqrt2(4/3)^{3/2}=2.177$, and so give a binomial law, as when tossing $8$ coins. The other fluorines smooth this binomial law, as shown below, with the bars being the binomial law, the magenta curve being the full law, and the blue dashed curve being the Gaussian law of the same variance.

\begin{center}
\begin{tikzpicture}[xscale=1.1,yscale=.95]
\draw[->] (-6,0)--(6.3,0) node[right] {\small $X$}; 
\draw[brown!70,fill=brown!15] (-4.899,0) rectangle (-3.811,0.045);
\draw[brown!70,fill=brown!15] (-3.810,0) rectangle (-2.722,0.358);
\draw[brown!70,fill=brown!15] (-2.721,0) rectangle (-1.633,1.256);
\draw[brown!70,fill=brown!15] (-1.633,0) rectangle (-0.545,2.512);
\draw[brown!70,fill=brown!15] (-0.544,0) rectangle (0.544,3.139);
\draw[brown!70,fill=brown!15] (0.545,0) rectangle (1.633,2.512);
\draw[brown!70,fill=brown!15] (1.633,0) rectangle (2.721,1.256);
\draw[brown!70,fill=brown!15] (2.722,0) rectangle (3.810,0.358);
\draw[brown!70,fill=brown!15] (3.811,0) rectangle (4.899,0.045);
\draw[blue,dashed,thick] plot[smooth] coordinates {(-5.500,0.009) (-5.300,0.013) (-5.100,0.020) (-4.900,0.030) (-4.700,0.043) (-4.500,0.061) (-4.300,0.086) (-4.100,0.120) (-3.900,0.163) (-3.700,0.219) (-3.500,0.289) (-3.300,0.376) (-3.100,0.482) (-2.900,0.609) (-2.700,0.756) (-2.500,0.925) (-2.300,1.114) (-2.100,1.321) (-1.900,1.542) (-1.700,1.773) (-1.500,2.007) (-1.300,2.237) (-1.100,2.456) (-0.900,2.653) (-0.700,2.823) (-0.500,2.958) (-0.300,3.051) (-0.100,3.098) (0.100,3.098) (0.300,3.051) (0.500,2.958) (0.700,2.823) (0.900,2.653) (1.100,2.456) (1.300,2.237) (1.500,2.007) (1.700,1.773) (1.900,1.542) (2.100,1.321) (2.300,1.114) (2.500,0.925) (2.700,0.756) (2.900,0.609) (3.100,0.482) (3.300,0.376) (3.500,0.289) (3.700,0.219) (3.900,0.163) (4.100,0.120) (4.300,0.086) (4.500,0.061) (4.700,0.043) (4.900,0.030) (5.100,0.020) (5.300,0.013) (5.500,0.009)};
\draw[magenta,very thick] plot[smooth] coordinates {(-5.500,0.002) (-5.300,0.005) (-5.100,0.011) (-4.900,0.022) (-4.700,0.034) (-4.500,0.049) (-4.300,0.068) (-4.100,0.102) (-3.900,0.158) (-3.700,0.237) (-3.500,0.323) (-3.300,0.399) (-3.100,0.476) (-2.900,0.595) (-2.700,0.788) (-2.500,1.033) (-2.300,1.251) (-2.100,1.390) (-1.900,1.495) (-1.700,1.683) (-1.500,2.011) (-1.300,2.378) (-1.100,2.609) (-0.900,2.640) (-0.700,2.606) (-0.500,2.706) (-0.300,2.970) (-0.100,3.207) (0.100,3.207) (0.300,2.970) (0.500,2.706) (0.700,2.606) (0.900,2.640) (1.100,2.609) (1.300,2.378) (1.500,2.011) (1.700,1.683) (1.900,1.495) (2.100,1.390) (2.300,1.251) (2.500,1.033) (2.700,0.788) (2.900,0.595) (3.100,0.476) (3.300,0.399) (3.500,0.323) (3.700,0.237) (3.900,0.158) (4.100,0.102) (4.300,0.068) (4.500,0.049) (4.700,0.034) (4.900,0.022) (5.100,0.011) (5.300,0.005) (5.500,0.002)};
\foreach \x in {-20,-10,10,20} {\draw (\x*.25,.06)--(\x*.25,-.06) node[below] {\tiny $\x$};} \node[below] at (0,-.02) {\tiny $0$};
\end{tikzpicture}
\end{center}

This is for a single direction $n$. The components of the field along different directions do not commute, and so do not form a classical random vector, although their second moments are those of Proposition 3.1. Thus, for frozen fluorines Theorem 2.3 is an approximation, which for the line b gives a broadening with standard deviation $2.3$ kHz, and so a full width of about $5.5$ kHz, if the shape is Gaussian. Such computations with frozen spins, by random sampling, were done in \cite{zhb} for the crystal ${\rm ThF}_4$, with widths of the same order of magnitude. However, the fluorines are not frozen, and as we will see next, they move quickly enough, for the line to be much narrower.

\section{The dance of the fluorines}

In the absence of an external magnetic field the fluorine spins $s^r=\sigma^r/2$ interact via their full dipolar interaction, which is as follows, with $\gamma_F=2\mu_F/\hbar$:
$$H=-\hbar\omega\sum_{r<r'}<s^r,K_{r-r'}s^{r'}>\quad,\quad\omega=\frac{\mu_0\gamma_F^2\hbar}{4\pi b^3}=3.28\times10^4\ {\rm s}^{-1}$$

We are interested in the following function, with the average being over all the quantum states of the spins, which is the correlation function of the field at the thorium site, with both the field and the time being in natural units, which are $\mu_0\mu_F/4\pi b^3$ and $1/\omega=30.5$ $\mu$s:
$$c(t)=\frac13\sum_i<X_i(t)X_i(0)>\quad,\quad X=\sum_rK_r\sigma^r$$

The thorium nucleus itself, whose field is weaker, by a factor of about $7$ or more, than that of a fluorine nucleus, is ignored here. We have the following result.

\begin{theorem}
In the fast regime, the decay rate of the channel $k$ of a clock line is
$$R_k=Q_k\,s\cdot\frac{\mu_0\mu_N^2}{16\pi\hbar b^3}\quad,\quad s=\int_0^\infty c(t)dt$$
with $\mu_0\mu_N^2/16\pi\hbar b^3=297\ {\rm s}^{-1}$ for ${\rm CaF}_2$. In particular, $R_k$ does not depend on the magnetic moment of the fluorine, and scales with the crystal as $b^{-3}$.
\end{theorem}

\begin{proof}
By Theorem 2.4, and by taking into account our units for the field and for the time, we have
$$R_k=\left(\frac{\mu_N}{\hbar}\right)^2Q_k\left(\frac{\mu_0\mu_F}{4\pi b^3}\right)^2\frac s\omega$$
and since $\omega=\mu_0\mu_F^2/\pi\hbar b^3$, this gives the formula in the statement.
\end{proof}

The fact that $\mu_F$ disappears is quite interesting, and has a simple explanation. Bigger fluorine moments would produce a bigger field, but would also make the fluorines move faster, and the $2$ effects cancel. In order to find now $s$, let us first look at the short times.

\begin{proposition}
We have $c(t)=c_0-\frac12c_2t^2+O(t^4)$ with $c_0=41.2876$ and
$$c_2=\frac1{12}\sum_{r<r'}\sum_{iab}\left(\sum_{cd}(K_r)_{ic}\epsilon_{cad}(K_{r-r'})_{db}+(K_{r'})_{ic}\epsilon_{cbd}(K_{r-r'})_{da}\right)^2=382.4$$
and the Gaussian function with the same $c_0,c_2$ has integral $c_0\sqrt{\pi c_0/2c_2}=17.0$.
\end{proposition}

\begin{proof}
The function $c$ is even, and $c''(0)=-\frac13\sum_i<\dot X_i^2>$. By computing commutators we have $\dot\sigma^r=\frac12\,\sigma^r\times\sum_{r'}K_{r-r'}\sigma^{r'}$, in our time units, and so $\dot X$ is a combination of the products $\sigma^r_a\sigma^{r'}_b$ with $r\neq r'$. These products being orthonormal, $<\dot X_i^2>$ is the sum of the squares of their coefficients, which gives the formula in the statement. The sum was computed on cubes of up to $16^3$ sites, with the program {\tt moments.py}, and extrapolated.
\end{proof}

There is no small parameter which would allow us to do better by pure thought, and for the full function $c(t)$ we have used simulations. It is well-known that the high temperature dynamics of the fluorine spins in ${\rm CaF}_2$ is very well described by classical spins, of length $\sqrt3/2$, as shown in \cite{efi}, by comparison with the experiments on the free induction decay. Here such classical spins have exactly the same $c_0,c_2$ as the quantum spins. We have simulated periodic lattices of $8^3,12^3,16^3$ spins, with the program {\tt bath.py}, by averaging over all the possible thorium sites, and the results are as follows.

\begin{center}
\begin{tikzpicture}
\draw[->] (0,0)--(8.6,0) node[right] {\small $t$}; \draw[->] (0,0)--(0,4.5) node[above] {\small $c(t)/c_0$};
\foreach \x/\n in {2/0.5,4/1,6/1.5,8/2} {\draw (\x,.06)--(\x,-.06) node[below] {\tiny $\n$};} \foreach \y/\n in {2/0.5,4/1} {\draw (.06,\y)--(-.06,\y) node[left] {\tiny $\n$};}
\draw[blue,dashed,thick] plot[smooth] coordinates {(0.000,4.000) (0.200,3.954) (0.400,3.819) (0.600,3.604) (0.800,3.323) (1.000,2.995) (1.200,2.636) (1.400,2.268) (1.600,1.906) (1.800,1.566) (2.000,1.256) (2.200,0.985) (2.400,0.755) (2.600,0.565) (2.800,0.413) (3.000,0.295) (3.200,0.206) (3.400,0.141) (3.600,0.094) (3.800,0.061) (4.000,0.039) (4.200,0.024) (4.400,0.015) (4.600,0.009) (4.800,0.005) (5.000,0.003) (5.200,0.002) (5.400,0.001) (5.600,0.000) (5.800,0.000) (6.000,0.000) (6.200,0.000) (6.400,0.000) (6.600,0.000) (6.800,0.000) (7.000,0.000) (7.200,0.000) (7.400,0.000) (7.600,0.000) (7.800,0.000) (8.000,0.000)};
\draw[brown,thick] plot[smooth] coordinates {(0.000,4.000) (0.400,3.896) (0.800,3.601) (1.200,3.161) (1.600,2.639) (2.000,2.096) (2.400,1.586) (2.800,1.147) (3.200,0.796) (3.600,0.535) (4.000,0.355) (4.400,0.240) (4.800,0.173) (5.200,0.137) (5.600,0.120) (6.000,0.112) (6.400,0.108) (6.800,0.103) (7.200,0.097) (7.600,0.090) (8.000,0.082)};
\draw[brown,only marks,mark=*,mark size=1.3pt] plot coordinates {(0.000,4.000) (0.400,3.896) (0.800,3.600) (1.200,3.157) (1.600,2.625) (2.000,2.070) (2.400,1.545) (2.800,1.091) (3.200,0.729) (3.600,0.463) (4.000,0.286) (4.400,0.179) (4.800,0.125) (5.200,0.105) (5.600,0.104) (6.000,0.110) (6.400,0.116) (6.800,0.118) (7.200,0.114) (7.600,0.105) (8.000,0.093)};
\draw[magenta,very thick] plot[smooth] coordinates {(0.000,4.000) (0.240,3.934) (0.480,3.744) (0.720,3.448) (0.960,3.077) (1.200,2.662) (1.440,2.235) (1.680,1.822) (1.920,1.444) (2.160,1.113) (2.400,0.833) (2.640,0.606) (2.880,0.428) (3.120,0.293) (3.360,0.193) (3.600,0.123) (3.840,0.075) (4.080,0.044) (4.320,0.024) (4.560,0.013) (4.800,0.006) (5.040,0.004) (5.280,0.002) (5.520,0.002) (5.760,0.002) (6.000,0.003) (6.240,0.003) (6.480,0.003) (6.720,0.003) (6.960,0.002) (7.200,0.002) (7.440,0.002) (7.680,0.002) (7.920,0.001)};
\node[magenta,right] at (4.6,3.4) {\small infinite lattice, simulation}; \draw[magenta,very thick] (4,3.4)--(4.5,3.4);
\node[blue,right] at (4.6,2.9) {\small Gaussian with the same $c_0,c_2$}; \draw[blue,dashed,thick] (4,2.9)--(4.5,2.9);
\node[brown,right] at (4.6,2.4) {\small $16$ spins: classical (curve), quantum (dots)}; \draw[brown,thick] (4,2.4)--(4.5,2.4);
\end{tikzpicture}
\end{center}

The function $c(t)$ is thus almost Gaussian, and vanishes, within the errors, after $t=1.5$. This absence of a slow tail is to be expected. Indeed, in zero field the only conserved quantity of the fluorine spins is their energy, which is even under time reversal, while the field $X$ is odd, and so the slow diffusion of the energy is not visible in $c(t)$. We have then:

\begin{center}
\begin{tabular}{|c|c|c|c|}
\hline
&lattice $12^3$&lattice $16^3$&Gaussian\\
\hline
$c(0)$&41.29(4)&41.25(4)&41.288\\
\hline
$s$&17.43(3)&17.37(3)&17.00\\
\hline
\end{tabular}
\end{center}

Regarding the quantum effects, we have considered the block of $16=2\times2\times4$ fluorine spins around the thorium site, without the rest of the crystal, and compared the exact quantum evolution, on the space $\mathbb C^{65536}$, with the classical one, with the program {\tt quantum.py}. The quantum integral, up to $t=4$, is smaller by $1\%$, namely $22.5$ instead of $22.8$, with the difference reaching $2\%$ at intermediate times. Since these $16$ spins already contain the whole first shell, and a good part of its environment, we can take $2\%$ as an estimate for the systematic error, and we obtain $s=17.4(4)$, as announced, with the error being thus an estimate, and not a bound. In physical units, the memory time of the field is $s/c_0\omega=12.8$ $\mu$s, to be compared with the value of $15$ $\mu$s used in \cite{kaz}, on the basis of a self-consistency argument.

The quantum effects can be estimated in the infinite crystal too, as follows. As mentioned above, the classical spins and the quantum spins have the same $c_0,c_2$. The first difference appears at the next order, $c(t)=c_0-\frac12c_2t^2+\frac1{24}c_4t^4+\ldots\,$, and can be computed exactly.

\begin{theorem}
Let $S^{ia}_{rr'}$ be the matrix formed by the coefficients of $\sigma^r_a\sigma^{r'}_b\sigma^{r'}_c$ in $\ddot X_i$, with $b,c=1,2,3$, made symmetric, and with its trace removed. We have then
$$c_4^{class}-c_4^{quant}=\frac25\sum_{ia}\sum_{r\neq r'}Tr\left(\left(S^{ia}_{rr'}\right)^2\right)$$
and for ${\rm CaF}_2$ this difference is $303.7$, with $c_4^{class}=11810(20)$ and $c_4^{quant}=11500(20)$.
\end{theorem}

\begin{proof}
We have $c_4=\frac13\sum_i<\ddot X_i^2>$, and $\ddot X_i$ is obtained by differentiating the products $\sigma^r_a\sigma^{r'}_b$ in $\dot X_i$. Since $\sigma^r_a,\sigma^{r'}_b$ commute at any time, the quantum formula is the classical one, with all the products made symmetric. The products of $3$ different spins, and the linear terms, have the same contributions in both cases, by orthogonality. What is left are the terms $\sigma^r_a\sigma^{r'}_b\sigma^{r'}_c$. In the quantum case the symmetric product of $\sigma^{r'}_b,\sigma^{r'}_c$ is $\delta_{bc}$, and only the trace survives, contributing to the linear terms. In the classical case the trace has the same contribution, and in addition we have the trace-free part, which is orthogonal to the rest. For a vector $v$ of length $\sqrt3$, uniform on the sphere, and a symmetric matrix $S$ of trace $0$, we have $<(v^tSv)^2>=\frac65Tr(S^2)$, and this gives the formula in the statement.

Regarding the numbers, which were obtained with the program {\tt fourth.py}, the above sum converges quickly, the sums over cubes of side $6,8,10$ being $301.84$, $302.98$, $303.36$, with the limit being $303.7$. As for $c_4^{class}$, this is an average over random configurations of the spins, with no dynamics needed. The formula was checked on $4$ spins, with the quantum and classical $c_4$ computed exactly, and with an agreement up to $6$ decimals.
\end{proof}

Thus $c_4$ is smaller by $2.6\%$ in the quantum case. In order to see what this means for $s$, we can use the simplest approximation matching $c_0,c_2,c_4$, which is $\dot c(t)=-\int_0^tM(t-u)c(u)du$ with $M$ Gaussian. This gives
$$s\simeq\frac{c_0^2}{c_2}\sqrt{\frac2\pi\left(\frac{c_4}{c_2}-\frac{c_2}{c_0}\right)}$$
which equals $16.5$ for the classical spins, and $16.2$ for the quantum ones. We are again at $2\%$, as with the $16$ spins, and with the same sign, the true value of $s$ being probably in the lower half of $17.4(4)$.

Let us record as well the main question which remains open, regarding the above dynamics.

\begin{question}
Is there an exact formula for the number $s=\int_0^\infty c(t)dt$, or at least, are there good rigorous bounds for it?
\end{question}

As explained above, the first $2$ moments and a Gaussian guess give $17.0$, against the value $17.4(4)$ coming from the simulations. This is surprisingly good, for such a simple guess, and it would be interesting to understand why. Adding the fourth moment, as we did after Theorem 4.3, does not improve the result, so the answer is probably not in the moments.

\section{The widths of the clock lines}

We can now put everything together. In what follows $\eta=0.57$, as measured for the main clock site \cite{kli}, \cite{zha}, and the thorium nucleus is assumed to see the fluorines of the perfect crystal.

\begin{theorem}
The full widths at half maximum due to the fluorine spins, for the various clock lines and polarizations, in the above model, are as follows, in Hz:
\begin{center}
\begin{tabular}{|c|c|c|c|c|c|c|}
\hline
line&$x$&$y$&$z$&average&whole line&coherence time\\
\hline
{\rm a}&214&616&229&500&349&0.69 {\rm ms}\\
\hline
{\rm b}&883&891&17&887&857&0.36 {\rm ms}\\
\hline
{\rm c}&708&115&831&767&646&0.42 {\rm ms}\\
\hline
{\rm d}&112&128&627&573&356&0.59 {\rm ms}\\
\hline
{\rm e}&395&568&326&461&433&0.71 {\rm ms}\\
\hline
\end{tabular}
\end{center}
with an error of about $5\%$, and with the unsplit line having width $1.34$ {\rm kHz}.
\end{theorem}

\begin{proof}
This follows from Theorem 4.1, which gives $\Delta\nu=R_k/\pi=1644\,Q_k$ Hz, with $s=17.4$, and from the values of $Q_k$ found in section 2. The average is over the $3$ polarizations, with the weights $p_k$ given there. As for the whole line, seen with isotropic light, without definite polarization, this is a sum of $3$ Lorentzians, with areas $p_k$ and widths $d_k$, and its full width at half maximum $D$ is the solution of the following equation:
$$\sum_k\frac{p_k/d_k}{1+(D/d_k)^2}=\frac12\sum_k\frac{p_k}{d_k}$$

Finally, the coherence time is that where the signal $\sum_kp_ke^{-\pi d_kt}$ of the whole line drops to $1/e$. Regarding the errors, we have $2\%$ for $s$, and about $4\%$ for the charges, coming from the nuclear moments. This is done by the programs {\tt widths.py} and {\tt lineshape.py}. 
\end{proof}

The difference between the average and the whole line is quite big for the lines a and d, because a narrow channel is seen mostly at the top of the line. For the line d, the channels $x,y$ have $11\%$ of the area, but $39\%$ of the height. For a single site and a single beam of unpolarized light, in the direction $k$, the channel $k$ is missing, because the magnetic field of the light is orthogonal to the beam. For instance with a beam along $z$ the whole lines a,b,c,d,e have widths $363,887,454,117,454$ Hz. In general, the $3$ channels are the basic objects here, the average gives the decay of the signal at short times, and the whole line is what a measurement without polarization would see.

In order to make sure that we are indeed in the fast regime, we can look at the product between the frozen linewidth and the memory time, which is $0.19$ for the line b, and smaller for the other lines. Also, we have directly tested the formula, by integrating the evolution equation of the coherence $M$ in the field coming from the simulation of the fluorines, with the program {\tt linetest.py}. For the $18$ channels, including those of the sixth line, the decay rates found in this way are bigger than those coming from Theorem 4.1 by $0$-$2\%$ for the small charges, and by $3$-$5\%$ for the big ones, which is within our errors.

As a function of the asymmetry $\eta$, the averages of the $3$ widths are as follows, with the vertical line being at $\eta=0.57$. Observe the symmetry at $\eta=1$, where the lines b,c become equivalent, and so do the lines a,d, due to the fact that we have $q=(0,-2,2)$ there.

\begin{center}
\begin{tikzpicture}[yscale=.95]
\draw[->] (0,0)--(8.5,0) node[right] {\small $\eta$}; \draw[->] (0,0)--(0,5.2) node[above] {\small Hz};
\foreach \y/\n in {1/200,2/400,3/600,4/800,5/1000} {\draw[gray!40] (0,\y)--(8,\y); \node[left] at (0,\y) {\tiny $\n$};}
\foreach \x/\n in {0/0,2/0.25,4/0.5,6/0.75,8/1} {\node[below] at (\x,0) {\tiny $\n$};}
\draw[gray,dashed] (4.57,0)--(4.57,5);
\draw[brown,thick] plot[smooth] coordinates {(0.000,2.025) (0.320,2.029) (0.640,2.042) (0.960,2.062) (1.280,2.089) (1.600,2.122) (1.920,2.159) (2.240,2.200) (2.560,2.242) (2.880,2.286) (3.200,2.330) (3.520,2.373) (3.840,2.414) (4.160,2.454) (4.480,2.491) (4.800,2.527) (5.120,2.559) (5.440,2.590) (5.760,2.618) (6.080,2.643) (6.400,2.667) (6.720,2.688) (7.040,2.707) (7.360,2.725) (7.680,2.741) (8.000,2.755)}; \draw[magenta,very thick] plot[smooth] coordinates {(0.000,4.549) (0.320,4.548) (0.640,4.546) (0.960,4.544) (1.280,4.539) (1.600,4.534) (1.920,4.528) (2.240,4.520) (2.560,4.512) (2.880,4.502) (3.200,4.491) (3.520,4.480) (3.840,4.467) (4.160,4.453) (4.480,4.438) (4.800,4.422) (5.120,4.405) (5.440,4.387) (5.760,4.368) (6.080,4.348) (6.400,4.328) (6.720,4.306) (7.040,4.284) (7.360,4.261) (7.680,4.237) (8.000,4.213)};
\draw[blue,thick] plot[smooth] coordinates {(0.000,3.274) (0.320,3.279) (0.640,3.292) (0.960,3.314) (1.280,3.344) (1.600,3.381) (1.920,3.422) (2.240,3.468) (2.560,3.517) (2.880,3.568) (3.200,3.620) (3.520,3.671) (3.840,3.722) (4.160,3.772) (4.480,3.820) (4.800,3.866) (5.120,3.911) (5.440,3.953) (5.760,3.993) (6.080,4.030) (6.400,4.066) (6.720,4.099) (7.040,4.130) (7.360,4.160) (7.680,4.187) (8.000,4.213)}; \draw[brown,thick,dashed] plot[smooth] coordinates {(0.000,2.935) (0.320,2.934) (0.640,2.933) (0.960,2.930) (1.280,2.927) (1.600,2.922) (1.920,2.918) (2.240,2.912) (2.560,2.907) (2.880,2.900) (3.200,2.894) (3.520,2.888) (3.840,2.881) (4.160,2.874) (4.480,2.866) (4.800,2.859) (5.120,2.851) (5.440,2.843) (5.760,2.834) (6.080,2.825) (6.400,2.815) (6.720,2.804) (7.040,2.793) (7.360,2.781) (7.680,2.769) (8.000,2.755)};
\draw[blue,thick,dashed] plot[smooth] coordinates {(0.000,2.466) (0.320,2.464) (0.640,2.461) (0.960,2.455) (1.280,2.447) (1.600,2.437) (1.920,2.426) (2.240,2.413) (2.560,2.399) (2.880,2.385) (3.200,2.370) (3.520,2.354) (3.840,2.339) (4.160,2.324) (4.480,2.309) (4.800,2.294) (5.120,2.280) (5.440,2.265) (5.760,2.252) (6.080,2.239) (6.400,2.226) (6.720,2.214) (7.040,2.203) (7.360,2.192) (7.680,2.181) (8.000,2.171)};
\node[magenta] at (1,4.75) {\small b}; \node[blue] at (1,3.5) {\small c}; \node[brown] at (1,3.1) {\small d}; \node[blue] at (1,2.63) {\small e}; \node[brown] at (1,1.85) {\small a};
\end{tikzpicture}
\end{center}

There are several comments to be made on this, as follows.

The measured linewidths are of $28.6$-$286$ kHz, and extrapolate to $24$-$91$ kHz at zero thorium concentration \cite{kli}, so they are dominated by the electric effects, and our widths are still hidden, by a factor of $25$ or more. However, in \cite{kli} it is argued that the part of the width which does not come from the electric field gradient is at most about $5$ kHz. Our result tells us how much of this must remain, in a perfect crystal.

Among the $5$ lines, the line b is the one which is the least sensitive to the variations of the electric field gradient, but the most sensitive to the fluorine spins. Thus, when the crystals will improve, the line b will lose its advantage. The electric and magnetic effects have opposite preferences, as shown by the table below, with the electric widths being the extrapolated ones from \cite{kli}.

\begin{center}
\begin{tabular}{|c|c|c|c|c|}
\hline
line&a&b&c&d\\
\hline
electric, extrapolated (kHz)&91(13)&23.6(9)&31(3)&50(6)\\
\hline
magnetic, whole line (kHz)&0.35&0.86&0.65&0.36\\
\hline
\end{tabular}
\end{center}

As a comparison, the full widths corresponding to the rates in \cite{kaz} are of $170$-$500$ Hz, with $500$ Hz for the line b. The increase to $890$ Hz, for the channels $x,y$, comes from the charge, which has doubled, with the field and its memory being basically the same.

The sensitivity of the line b comes from the charge $(\mu_e-\mu_g)^2/\mu_N^2$, at $\eta=0$. For a nucleus with $\mu_e\simeq\mu_g$ this would be almost $0$. Thorium has $\mu_e\simeq-\mu_g$, which is the worst possible case for the line b, and also the reason for the very small width of its dark channel.

The polarization matters. For a single site with known axes, rotating the magnetic field of the light changes the width of the line c by a factor of $7$, and that of the line d by a factor of $5.6$, the price to pay being that the narrow channels are weak. In a crystal there are several orientations of each site, so several channels are superposed, and the decay of the coherence is then a sum of exponentials, with the narrow channels surviving the longest.

The following picture shows the decay of the coherence for the line c, in its $3$ polarizations, over the first millisecond, according to our formulas.

\begin{center}
\begin{tikzpicture}
\draw[->] (0,0)--(8.5,0) node[right] {\small ms}; \draw[->] (0,0)--(0,3.5);
\foreach \x/\n in {2/0.25,4/0.5,6/0.75,8/1} {\draw (\x,.05)--(\x,-.05) node[below] {\tiny $\n$};} \draw (.05,3)--(-.05,3) node[left] {\tiny $1$};
\draw[magenta,very thick,domain=0:8,samples=60] plot (\x,{3*exp(-.0452*\x)}); \node[magenta] at (6.5,2.5) {\small $y$};
\draw[blue,thick,domain=0:8,samples=60] plot (\x,{3*exp(-.278*\x)}); \node[blue] at (4.6,1.1) {\small $x$};
\draw[brown,thick,domain=0:8,samples=60] plot (\x,{3*exp(-.326*\x)}); \node[brown] at (3,.85) {\small $z$};
\end{tikzpicture}
\end{center}

\section{Strong magnetic fields}

What happens if we put the crystal in a magnetic field $B_0$, along a unit vector $n$? In this section we assume that $B_0$ is strong, say of $0.3$-$1$ T, which means much stronger than the few gauss coming from the fluorines, but with its effect on thorium being much weaker than the quadrupole effects, which are of tens of MHz.

The fluorine spins precess then quickly around $n$, and $2$ things change. First, only the part of the dipolar interaction commuting with the total spin along $n$ survives, and with $s^r_n=<s^r,n>$ the Hamiltonian becomes
$$H=-\frac{\hbar\omega}{2}\sum_{r<r'}<K_{r-r'}n,n>\left(3s^r_ns^{r'}_n-<s^r,s^{r'}>\right)$$

Second, the slow part of the field at the thorium site, in our usual units, becomes
$$X=\sum_rK_rn\,\sigma^r_n$$
with the rest oscillating at the Larmor frequency of fluorine, which is of $40$ MHz at $1$ T, and being not felt by thorium. The component of $X$ along $n$ has the following remarkable property.

\begin{proposition}
The component of the slow field along $n$ has variance
$$<X_n^2>=\sum_r\frac{1}{|r|^6}\left(\frac{3<r,n>^2}{|r|^2}-1\right)^2=38.93-37.35(n_x^4+n_y^4+n_z^4)$$
which equals $1.573$, $20.25$, $26.48$ for $n$ along $001$, $110$, $111$. In the case $001$, the contribution of the $8$ nearest neighbors vanishes, and this remains true when these neighbors are displaced radially.
\end{proposition}

\begin{proof}
The first formula is clear from $X_n=\sum_r<K_rn,n>\sigma^r_n$. This quantity being a polynomial of degree $4$ in $n$, invariant under the symmetries of the cube, it is of the form $\alpha+\beta(n_x^4+n_y^4+n_z^4)$, and the numbers are obtained by summing over the lattice. As for the last assertion, at the corners of the cube we have $<r,n>^2/|r|^2=1/3$, which gives $3<r,n>^2/|r|^2-1=0$, and this only depends on the direction of $r$.
\end{proof}

In other words, when seen from the thorium nucleus, the fluorines of the cube sit at the magic angle with respect to the axis $001$, the one with $\cos^2\theta=1/3$, well-known from nuclear magnetic resonance. What remains, $1.573$, is only $4\%$ of the zero field value $41.29$. Also, if one of these fluorines is displaced by a small angle $\delta$, its contribution is $8\delta^2/|r|^6$, which is of second order.

\begin{center}
\begin{tikzpicture}[scale=1.1]
\draw[blue!50] (0,0) rectangle (2,2); \draw[blue!50] (.9,.55) rectangle (2.9,2.55);
\foreach \x in {0,2} \foreach \y in {0,2} \draw[blue!50] (\x,\y)--++(.9,.55);
\foreach \x/\y in {0/0,2/0,0/2,2/2,.9/.55,2.9/.55,.9/2.55,2.9/2.55} {\draw[brown,thin] (1.45,1.275)--(\x,\y); \fill[blue!60] (\x,\y) circle (.09);}
\draw[->,very thick,magenta] (1.45,-.5)--(1.45,3.3) node[above] {\small $B_0$, along $001$}; \fill[magenta] (1.45,1.275) circle (.14);
\draw[brown,thick] (1.45,1.95) arc (90:41:.675); \node[brown] at (2.03,2.12) {\small $\theta$};
\node[right] at (4,1.7) {\small $\cos^2\theta=1/3$ for the $8$ fluorines}; \node[right] at (4,1.1) {\small $3\cos^2\theta-1=0$};
\end{tikzpicture}
\end{center}
Regarding now the thorium nucleus, its doublets are split by the field $B_0$, and we have the following result, valid for an arbitrary direction of the field.

\begin{theorem}
In a strong magnetic field $B_0n$, with $n$ written in the basis of the principal axes of the electric field gradient, each clock line splits into $4$ lines, whose energies are shifted by
$$\pm\left(|a_*n|\pm|c_*n|\right)\mu_NB_0\quad,\quad a_*n=(a_in_i)\quad,\quad c_*n=(c_in_i)$$
and their fluorine widths are $<\beta w,w>\cdot\mu_0\mu_N^2/16\pi^2\hbar b^3$, where
$$w_i=\frac{a_i^2n_i}{|a_*n|}\pm\frac{c_i^2n_i}{|c_*n|}$$
and where $\beta_{ij}=\int_0^\infty<X_i(t)X_j(0)>dt$ are the memory integrals of the slow field $X$. This is to first order in $X$, and assuming $a_*n,c_*n\neq0$.
\end{theorem}

\begin{proof}
In a field $B$, the doublets have energies $\pm\mu_N|a_*B|$ and $\pm\mu_N|c_*B|$, and with $B=B_0n$ this gives the first assertion. Next, when $B_0$ is strong enough, the slow field $X$ cannot flip the thorium spin, whose Larmor frequencies, given by $|a_*n|$ and $|c_*n|$, are much bigger than the frequencies present in $X$. Thus, this slow field only modulates the energies, and the derivative of $|a_*B|$ with respect to $B_i$ being $a_i^2B_i/|a_*B|$, the frequencies of our $4$ lines are modulated by $\pm\mu_N<w,X>$. The result follows then as in Theorem 4.1.
\end{proof}

When $n$ is one of the principal axes, things simplify, the lines being shifted by $\pm(a_n\mp c_n)\mu_NB_0$, and $w$ being proportional to $n$, with coefficient $a_n\mp c_n$. Moreover, by Theorem 2.1, the lines with $a_n-c_n$ are seen with light having its magnetic field along $n$, and those with $a_n+c_n$ are seen with light having its magnetic field across $n$. Thus, the transverse $g$-factors do not matter any longer, and the noise is the one along $n$.

It remains to compute the memory integrals. The memory of $X$ is longer than in zero field, because the magnetization along $n$ is now conserved, and can only diffuse. This gives a tail of type $t^{-3/2}$ for the correlation function. In order to have precise values for the integrals, this tail must be treated with care. We have done this with the program {\tt modes.py}, as follows. The magnetization is decomposed into waves, of wave vector $q$, on periodic lattices, and the integral is computed for each wave separately, with the slow waves decaying as $e^{-<Dq,q>t}$, with $D$ being the diffusion tensor. The remaining error, coming from the fact that the integral of the singular function $1/<Dq,q>$ near $q=0$ is replaced by a sum, is then computed exactly, and removed.

Here are the correlation functions, for the component $X_n$ along the field, with their tails, with the curves being obtained with the program {\tt strong.py}:

\begin{center}
\begin{tikzpicture}
\draw[->] (0,0)--(8.6,0) node[right] {\small $t$}; \draw[->] (0,0)--(0,4.4) node[above] {\small $<X_n(t)X_n(0)>$};
\foreach \x/\n in {2/3,4/6,6/9,8/12} {\draw (\x,.06)--(\x,-.06) node[below] {\tiny $\n$};} \foreach \y/\n in {1.5/10,3/20} {\draw (.06,\y)--(-.06,\y) node[left] {\tiny $\n$};}
\draw[brown,thick] plot[smooth] coordinates {(0,3.97) (.333,3.79) (.667,3.469) (1.333,2.526) (2,1.743) (2.667,1.214) (4,.640) (5.333,.363) (6.667,.210) (8,.128)};
\draw[blue,thick] plot[smooth] coordinates {(0,3.04) (.333,2.82) (.667,2.432) (1.333,1.585) (2,1.044) (2.667,.718) (4,.370) (5.333,.205) (6.667,.121) (8,.077)};
\draw[magenta,very thick] plot[smooth] coordinates {(0,.236) (.667,.171) (1.333,.117) (2,.087) (2.667,.067) (4,.043) (5.333,.029) (6.667,.021) (8,.015)};
\node[brown,right] at (4.6,3.3) {\small $n$ along $111$}; \draw[brown,thick] (4,3.3)--(4.5,3.3);
\node[blue,right] at (4.6,2.8) {\small $n$ along $110$}; \draw[blue,thick] (4,2.8)--(4.5,2.8);
\node[magenta,right] at (4.6,2.3) {\small $n$ along $001$}; \draw[magenta,very thick] (4,2.3)--(4.5,2.3);
\end{tikzpicture}
\end{center}

The results for lattices of $12^3$, $16^3$, $24^3$ spins agree, up to a few percent, and are as follows:

\begin{center}
\begin{tabular}{|c|c|c|c|c|}
\hline
&zero field&$001$&$110$&$111$\\
\hline
variance, along $n$&41.29&1.573&20.25&26.48\\
\hline
memory integral, along $n$&17.4(4)&8.0(5)&65(3)&99(2)\\
\hline
memory integral, across $n$&17.4(4)&32(6)&26(3)&28(1)\\
\hline
\end{tabular}
\end{center}

Here the statistical errors are of about $1$-$2\%$, and the errors given come from the fact that our spins are classical. We have estimated them with the program {\tt quantumstrong.py}, on the same block of $16$ spins as before, where the quantum integrals are smaller than the classical ones, by $7\%$, $4\%$, $1\%$ along $n$, and by up to about $18\%$, $10\%$, $2\%$ across $n$, up to the time $t=6$. In the infinite crystal, the computation in Theorem 4.3, done for $X_n$, gives a quantum $c_4$ which is smaller by $11\%$, $4\%$, $2\%$, for the $3$ directions, in agreement with this.

For $n$ along $001$ and $111$ all the directions across $n$ are equivalent, but for $n$ along $110$ they are not, the integral being $44$ along $001$, and $8$ along $1\bar10$, with the average being $26$.

As an independent check, the diffusion coefficient along the field can be compared with the experiments. Our simulations give $D=6.3(4)\times10^{-12}$ and $4.4(2)\times10^{-12}$ cm$^2$/s for $n$ along $001$ and $111$, and the measured values are $7.1\times10^{-12}$ and $5.3\times10^{-12}$ in \cite{zco}, and $6.4(9)\times10^{-12}$ and $4.4(5)\times10^{-12}$ in \cite{bou}.

We can now go back to thorium. We first have the following result, which requires nothing else than a mirror plane for the thorium site.

\begin{theorem}
Assume that the thorium site has a mirror plane, containing the main axis $z$ of the electric field gradient, and which is a $110$ plane of the crystal. In a strong magnetic field orthogonal to this plane, at $\eta=0.57$, and with the fluorines being those of the perfect lattice, the line {\rm b} splits into $2+2$ lines of comparable strength, with widths
$$26\ {\rm Hz}\ ,\ 44\ {\rm Hz}\qquad{\rm or}\qquad 18\ {\rm Hz}\ ,\ 30\ {\rm Hz}$$
depending on whether the field is along the principal axis $x$, or $y$. This is to be compared with the zero field width, which is $857$ {\rm Hz}.
\end{theorem}

\begin{proof}
By symmetry, the direction $n$ orthogonal to the mirror plane is a principal axis, and since this axis is not $z$, it is $x$ or $y$. For the line b we have
$$a_x=0.075\quad,\quad c_x=0.010\quad,\quad a_y=-0.062\quad,\quad c_y=0.008$$
so that the slopes $a_n\mp c_n$ are $0.065,0.085$ along $x$, and $-0.070,-0.054$ along $y$. By symmetry again, the component $X_n$ is not correlated with the other ones, and with the memory integral $65$ along $110$ we obtain the widths in the statement.
\end{proof}

What happens here is that the $2$ doublets of the line b, coming from $\pm5/2$ and $\pm3/2$, have their magnetic moments basically along $z$, and so in a strong field orthogonal to $z$, they become almost non-magnetic. Let us also mention that:

(1) The field must be strong enough, in order to beat the fluorine field along $z$, where the doublets are very sensitive. We have tested this directly, with the program {\tt mirrortest.py}, by integrating the evolution of the doublets, with the whole slow field included, with the axis $z$ along $001$, and also at $10.7$ degrees from it. The widths agree with the above ones up to $1\%$ at $0.3$ T and at $1$ T, while at $0.1$ T they are still bigger, by $20$-$85\%$.

(2) The approximation by doublets is good. By diagonalizing exactly the energy of the $2$ nuclear states, which are matrices of size $6$ and $4$, with the program {\tt exactfield.py}, the slopes at $1$ T are the above ones, up to $3\%$.

(3) The lines move with the field, by $41$-$65$ Hz/G, and so the field must be very homogeneous and stable. This is the price to pay, and we will be back to this question in section 11.

(4) For a mirror plane which is a $001$ plane of the crystal the same result holds, with the memory integral being $8$ instead of $65$, and so with widths which are $8$ times smaller, of $2$-$6$ Hz.

Let us discuss now the fields along the main axis $z$. Here we have:

\begin{theorem}
In a strong magnetic field along a cubic axis, which is the main axis $z$ of the electric field gradient, at $\eta=0.57$, the widths due to the fluorine spins, as given by Theorem 6.2, are as follows, in Hz:
\begin{center}
\begin{tabular}{|c|c|c|c|c|c|}
\hline
line&{\rm a}&{\rm b}&{\rm c}&{\rm d}&{\rm e}\\
\hline
light across the field&68&401&3.6&24&127\\
\hline
light along the field&4.2&0.0&19&231&78\\
\hline
zero field, whole line&349&857&646&356&433\\
\hline
\end{tabular}
\end{center}
with an error of about $10\%$, for the thorium nucleus in a perfect fluorine lattice.
\end{theorem}

\begin{proof}
This follows as before, with the memory integral being $8.0$, and with the numbers $a_z,c_z$ being as follows:
\begin{center}
\begin{tabular}{|c|c|c|c|c|c|}
\hline
line&a&b&c&d&e\\
\hline
$a_z$&$-0.113$&0.365&$-0.113$&0.365&0.365\\
\hline
$c_z$&$-0.188$&0.363&0.044&$-0.188$&0.044\\
\hline
\end{tabular}
\end{center}
which come from Theorem 1.3. We have tested this directly too, by integrating, with the program {\tt strongtest.py}, the evolution of the thorium doublets in a field of $0.1$ T, with all the components of the slow field included. The signals found in this way agree with the above, up to about $0.5\%$.
\end{proof}

The line c is thus the big winner here, with $61\%$ of its strength being in the light along $z$, where the width drops by a factor of about $35$, and $39\%$ in the light across $z$, where the width drops by a factor of about $180$.

There is a subtlety here, coming from the slow tail of the correlation function. If this function is $C(t)\simeq At^{-3/2}$ for $t$ big, with integral $\beta$, then the signal is $e^{-gF(t)}$, with
$$F(t)=\int_0^t(t-u)C(u)du=\beta t-4A\sqrt t+o(\sqrt t)$$
and with $g$ being a constant, and so is not exactly exponential, and decays at first more slowly than what Theorem 6.2 says. By Fourier transforming such signals, with the program {\tt lineshape.py}, we find that the big widths in the above table are overestimated, with $68,401,127,231,78$ Hz becoming $62,321,112,195,71$ Hz at half maximum, while the small ones, and those in Theorem 6.3, change by at most $6\%$.

In practice, the main axis $z$ can be tilted with respect to the cubic axis. With the field staying along the cubic axis, Theorem 6.2 gives the following widths for the line c, in Hz, for a tilt in the planes $xz$ and $yz$, with the $2$ numbers being those for the lines with the signs $-$ and $+$, computed with the program {\tt tilt.py}:

\begin{center}
\begin{tabular}{|c|c|c|c|c|}
\hline
tilt&$0^\circ$&$5^\circ$&$10.7^\circ$&$20^\circ$\\
\hline
plane $xz$&3.6, 19&3.7, 20&4.3, 26&5.6, 39\\
\hline
plane $yz$&3.6, 19&41, 196&58, 480&33, 720\\
\hline
\end{tabular}
\end{center}

Thus, a tilt in the plane $xz$ is harmless, and a tilt in the plane $yz$ is not, due to the fact that $a_y,c_y$ are big for the line c. By comparison, Theorem 6.3 has no such problem.

\section{The fluorine spectra}

We have seen that in a strong field, what matters is the slow field $X=X_n$ of the fluorines. So far we have used its memory integral, and we discuss now its whole spectrum, for $2$ reasons. First, this spectrum was measured, long ago, and at our site, so that our computations can be tested. Second, this is what we will need when driving the fluorines, in section 8. The spectrum at the frequency $\nu$ is the following quantity:
$$S_n(\nu)=\int_0^\infty<X_n(t)X_n(0)>\cos(2\pi\nu t)dt$$

Our simulations, with the program {\tt drive.py}, give the following values, with $n$ along $001$, $110$, $111$:
\begin{center}
\begin{tabular}{|c|c|c|c|c|c|c|}
\hline
$\nu$ (kHz)&5.2&10.4&15.7&20.9&26.1&31.3\\
\hline
$001$&0.57&0.17&0.055&0.018&0.0058&0.0020\\
\hline
$110$&8.0&1.2&0.20&0.034&0.0053&0.0007\\
\hline
$111$&7.9&0.58&0.040&0.0023&0.0001&0.0000\\
\hline
\end{tabular}
\end{center}

Thus, at each step of $5.2$ kHz, which is our unit $\omega/2\pi$, the spectrum gets divided by about $3$ along $001$, by $6$-$7$ along $110$, and by $14$-$19$ along $111$. In other words, the spectrum is basically an exponential.

Regarding now the experiments, the rare isotope calcium-43 sits in the crystal at the same place as thorium, and in \cite{mhw} the rate at which these nuclei exchange energy with the fluorines was measured by double resonance, as function of the frequency $\nu$. This rate is proportional to $S_n(\nu)$, with everything being known, including the prefactor, and the surprising conclusion in \cite{mhw} was that the spectrum is very close to an exponential. In order to compare, we have redone our simulations for the crystal used there, whose axis was slightly tilted, so that the magnetic field was at $5.0$ and $5.8$ degrees from the ideal directions $110$ and $111$, with the program {\tt calcium.py}. The results, with no adjustable parameter, are as follows, with the circles being the measured rates, read from Figure 8 in \cite{mhw}:

\begin{center}
\begin{tikzpicture}[yscale=.74]
\draw[->] (0,.55)--(8.9,.55) node[right] {\small $\nu$ (kHz)}; \draw[->] (0,.55)--(0,4.75) node[above] {\small rate (s$^{-1}$)};
\foreach \x/\n in {1.2/2,2.4/4,3.6/6,4.8/8,6/10,7.2/12,8.4/14} {\draw (\x,.61)--(\x,.49) node[below] {\tiny $\n$};}
\foreach \y/\n in {1.15/10,2.3/100,3.45/1000,4.6/10000} {\draw (.06,\y)--(-.06,\y) node[left] {\tiny $\n$};}
\draw[blue,thick] plot[smooth] coordinates {(0.000,3.920) (0.600,3.749) (1.200,3.536) (1.800,3.331) (2.400,3.134) (3.000,2.956) (3.600,2.784) (4.200,2.611) (4.800,2.437) (5.400,2.263) (6.000,2.090) (6.600,1.918) (7.200,1.748) (7.800,1.583) (8.400,1.417)};
\draw[magenta,thick] plot[smooth] coordinates {(0.000,4.125) (0.600,3.957) (1.200,3.716) (1.800,3.464) (2.400,3.224) (3.000,2.979) (3.600,2.740) (4.200,2.504) (4.800,2.264) (5.400,2.023) (6.000,1.789) (6.600,1.549) (7.200,1.308) (7.800,1.070) (8.400,0.830)};
\foreach \x/\y in {1.128/3.515,1.176/3.507,1.734/3.309,2.190/3.164,2.928/2.943,3.300/2.766,3.660/2.739,4.230/2.602,4.674/2.415,5.424/2.215,6.048/2.000,7.584/1.595} \draw[blue] (\x,\y) circle (.055 and .074);
\foreach \x/\y in {0.882/3.776,1.176/3.700,1.212/3.642,1.458/3.498,1.734/3.440,2.424/3.100,2.490/3.069,2.916/2.917,3.618/2.696,3.636/2.610,4.194/2.427,4.584/2.168,4.830/2.162,5.832/1.726,5.928/1.739,6.024/1.619,6.534/1.494,6.876/1.329,7.074/1.165,7.188/1.155,7.632/1.034} \draw[magenta] (\x,\y) circle (.055 and .074);
\node[blue,right] at (5.6,4.2) {\small $n$ along $110$}; \draw[blue,thick] (5,4.2)--(5.5,4.2);
\node[magenta,right] at (5.6,3.7) {\small $n$ along $111$}; \draw[magenta,thick] (5,3.7)--(5.5,3.7);
\end{tikzpicture}
\end{center}

The slopes of the $2$ lines agree very well. The corresponding decay constants, in $e^{-2\pi\nu\tau}$, are $\tau=56$ and $76$ $\mu$s in our simulations, and $57$ and $78$-$80$ $\mu$s in the experiment. Regarding the absolute values, the measured rates are on average $9\%$ below ours along $110$, and $18\%$ below ours along $111$. According to \cite{mhw} the experimental uncertainty is of about $10\%$, with the measured rates being probably slightly too small, due to the slow diffusion of the heat of the fluorines. A part of the difference comes from the fact that our spins are classical. Indeed, for the block of $16$ spins, with the program {\tt quantumspectrum.py}, the quantum spectrum is the same as the classical one up to $5\%$, for $\nu$ up to $8$ kHz, and then is smaller, by $20$-$25\%$ at $13$ kHz.

Also measured in \cite{mhw} is the coherence time of the calcium-43 nuclei, which is given by $S_n(0)$, and so by our memory integral along $n$. The values there, with the electric effects removed, are $492$ $\mu$s and $245$ $\mu$s for the $2$ directions, with errors of about $10\%$, and we find $390$ $\mu$s and $259$ $\mu$s. Thus we have a good agreement along $111$, and a difference of about $2$ standard deviations along $110$. For a theoretical study of these measurements, by using memory functions, we refer to \cite{dtw}.

As a conclusion, the calcium-43 nuclei, which feel the same field as the thorium nuclei, confirm our computations, with a precision of $10$-$20\%$, and when there is a difference, this is mostly in the sense that the noise is smaller than what we say.

Getting back now to the mathematics, and to the exponential spectra found above, both in the simulations and in the experiments, this exponential decrease can be proved, in an integrated form, for the exact quantum dynamics, and with no randomness assumption on the couplings. Let us write the Hamiltonian in section 6, in units of $\hbar\omega$, and with coordinates $1,2,3$ for the spins, with $3$ being the direction of $n$, as follows:
$$V=-\sum_{r<r'}J_{rr'}\left(s^r_3s^{r'}_3-\frac12s^r_1s^{r'}_1-\frac12s^r_2s^{r'}_2\right)\quad,\quad J_{rr'}=<K_{r-r'}n,n>$$

We will be interested too in what happens when adding a field of strength $\nu_1$, in the direction $1$, orthogonal to $n$, because this is the Hamiltonian of the fluorines driven at resonance, as we will see in section 8. We use the scalar product $<A,B>=tr(AB^*)$, with $tr$ being the normalized trace. The operators $A\to[V,A]$, and $A\to[V-\nu_1\sum_rs^r_1,A]$ with the extra field, are self-adjoint, and change the weight in a simple way, as we will see below. The noise of an operator $X$ at the frequency $\nu$, in units of $\omega$, is given by their spectral measures $\mu_X$ and $\mu_X'$, of total mass $||X||^2$. We have:

\begin{theorem}
Assume that $J$, with $J_{rr}=0$, has its spectrum in an interval of length $2h$. This is always true with $h=12$. Then for any finite set of fluorines, and any $X=\sum_rb_r\sigma^r_3$, as for instance the components of the slow field, we have, with $c=\sqrt5\,h/4$:
\begin{enumerate}
\item Without the extra field, $\int\cosh(tx)d\mu_X(x)\leq||X||^2/\cos^2(ct)$ for $0\leq t<\pi/2c$.
\item With the extra field, if an interval $K$ is at distance $a>0$ from all the odd multiples of $\nu_1$, then $\mu_X'(K)\cosh(ta)\leq||X||^2/\cos^2(ct)$, for the same values of $t$.
\end{enumerate}
In particular, both the masses $\mu_X(|x|\geq a)$ and $\mu_X'(K)$ are bounded by the quantity
$$2(1+\lambda^2)e^{-2\lambda\arctan\lambda}||X||^2$$
with $\lambda=a/2c$, and so decrease exponentially with $a$.
\end{theorem}

\begin{proof}
We first prove that $J$ has its spectrum in $[-16,8]$. On $\mathbb R^3$, the convolution by $\partial_n^2(1/|x|)$ is the multiplication by $-4\pi<n,\xi>^2/|\xi|^2$ of the Fourier transform, with spectrum $[-4\pi,0]$. Consider the normalized indicator functions of the balls of radius $1/2$ around our sites. By symmetry, and since harmonic functions have the mean value property, the matrix of our operator on these functions is $-\frac{4\pi}{3}+\frac\pi6J$, and so $\frac\pi6J$ has spectrum in $[-\frac{8\pi}3,\frac{4\pi}3]$, as claimed.

Consider now the operators of weight $p$, which are the combinations of products of Pauli matrices at $p$ distinct sites. Since the matrices $\sigma_i\otimes\sigma_i$ and $\sigma_j\otimes\sigma_k$ commute, or have a product of weight $1$, the operator $A\to[V,A]$ changes the weight by exactly $\pm1$. Let $A$ have weight $p$, and be supported on a set $S$. The part of $[V,A]$ which adds a site $r'\notin S$ is
$$-\sum_id_i\left(\sum_{r\in S}J_{rr'}[s^r_i,A]\right)s^{r'}_i\quad,\quad d=\left(-\frac12,-\frac12,1\right)$$

Since $r\neq r'$, we can add a constant to $J$, so as to have $||J||\leq h$. Since $||s_i||^2=\frac14$, and since $\sum_id_i^2||[s^r_i,A]||^2\leq\frac54||A||^2$ for each $r\in S$, by looking at the $3$ Pauli matrices, the sum over $r'$ of the squared norms is at most $\frac14\cdot h^2\cdot\frac54\,p||A||^2=c^2p||A||^2$. For an arbitrary $A$ of weight $p$, a set with $p+1$ elements is obtained from at most $p+1$ sets $S$, and we conclude that the part of $A\to[V,A]$ going from weight $p$ to weight $p+1$ has norm at most $b_p=c\sqrt{p(p+1)}$. The part going from $p+1$ to $p$ is the adjoint of it, and so has norm at most $b_p$ too.

(1) The number $\int x^{2m}d\mu_X(x)=<[V,[V,\ldots[V,X]]],X>$ is a sum over the paths of length $2m$ on the weights, from $1$ to $1$, and so is at most $||X||^2(T^{2m})_{11}$, with $T$ being the matrix having entries $b_p$ at the positions $(p,p+1)$ and $(p+1,p)$, and $0$ elsewhere. But with $z=\tan(ct)$, the vector
$$u_p(t)=\frac{\sqrt p\,z^{p-1}}{\cos^2(ct)}$$
satisfies $u_p(0)=\delta_{p1}$ and $u_p'=b_{p-1}u_{p-1}+b_pu_{p+1}$, as one can see by differentiating. By looking at the Taylor coefficients at $t=0$, this gives $\sum_m(T^{2m})_{11}t^{2m}/(2m)!=u_1(t)=1/\cos^2(ct)$, and the first assertion.

(2) Let $W(A)=[V,A]$, $D(A)=[\sum_rs^r_1,A]$, and $L=W-\nu_1D$. The half turn of all the spins around the axis $1$ leaves $V$ invariant, and changes the sign of $X$. On the space of operators whose sign is changed, $D$ has odd eigenvalues, and preserves the weight. Let $K=[y-\delta,y+\delta]$, and let $P$ be the spectral projection of $L$ corresponding to $K$. Then $B=\nu_1D+y$ is invertible on our space, with $||B^{-1}||\leq1/(a+\delta)$, and from $W-B=L-y$ we obtain
$$P=PWB^{-1}-(L-y)PB^{-1}=\sum_{j\geq0}(-1)^j(L-y)^jPWB^{-j-1}$$
with the series converging, because $||(L-y)P||\leq\delta$. By using this formula $m$ times, and applying the result to $X$, we obtain products of $m$ factors $W$, and of powers of $B^{-1}$, which preserve the weight. As in the proof of (1), such a product applied to $X$ has norm at most $||T^me_1||\cdot||X||$ times the corresponding power of $1/(a+\delta)$, with $e_1$ being the first basis vector, and by summing over the $m$ indices $j$ we obtain:
$$||PX||\leq\left(\sum_{j\geq0}\frac{\delta^j}{(a+\delta)^{j+1}}\right)^m||T^me_1||\cdot||X||=a^{-m}||T^me_1||\cdot||X||$$

But $||PX||^2=\mu_X'(K)$ and $||T^me_1||^2=(T^{2m})_{11}$, and so by multiplying by $t^{2m}a^{2m}/(2m)!$ and summing over $m$, we obtain the result.

Finally, for the last assertion we use $\cosh(ta)\geq\frac12e^{ta}$, with $t$ given by $\tan(ct)=\lambda$.
\end{proof}

Observe that $1/\cos^2(ct)$ is the Laplace transform of a well-known law, namely the following law of Meixner \cite{mei}, having $b_p=c\sqrt{p(p+1)}$ as Jacobi parameters, a fact which appears as well in the theory of operator growth \cite{pca}:
$$\frac{x}{2c^2\sinh(\pi x/2c)}\,dx$$

In other words, the even moments of the fluorine spectra are bounded by those of a Meixner law. In terms of time, the theorem says that the correlation function of $X$ is analytic for $|Im(t)|<\pi/2c$.

The constants do not depend on the number of spins, and so the result passes to the infinite crystal. To be more precise, since $(J_{rr'})$ has square summable rows, the operators $W,L$ make sense on the combinations of finite products of Pauli matrices. These are analytic vectors, by the above estimates, so by a theorem of Nelson the operators are essentially self-adjoint, and the spectral measures for finite boxes converge to those of the infinite crystal.

In (2) the odd multiples of $\nu_1$ cannot be replaced by $\pm\nu_1$. Indeed, for $3$ fluorines on a line along the field, and with $X$ coming from the middle one, perturbation theory gives a mass of about $9/(32768\nu_1^4)$ near $3\nu_1$, which is not exponentially small, as checked with {\tt harmonic.py}.

Regarding the constants, in the proof we have used balls of radius $1/2$, which are disjoint. With balls of radius $\rho\in[1/2,1/\sqrt2]$ only those of the nearest neighbors overlap, and the corrections, which are explicit, can be bounded by their sums over the rows. With $\rho=1/\sqrt2$ and $\rho=4^{-1/3}$ for the lower and the upper bound, this gives, for any direction $n$:
$$6-12\sqrt2\leq J\leq6$$

Thus we can take $h=6\sqrt2=8.49$, as one can check with the program {\tt lattice.py}. For more on such uses of harmonic functions, and on such lattice sums, see \cite{bgw}, \cite{giu}. With this value of $h$, the bound in (1) decreases by a factor of $e$ when the frequency increases by $16$ kHz. Numerically, with the program {\tt jspectrum.py}, the spectrum of $J$ on the infinite lattice is $[-9.69,5.35]$, $[-8.38,4.84]$, $[-8.38,4.19]$ for $n$ along $001$, $110$, $111$, and so we can take $h=7.53$, $6.62$, $6.29$, and the above $16$ kHz become $14$, $12$, $12$ kHz. The real spectra, from the above table, decrease by $e$ every $4.7$, $2.8$, $1.9$ kHz, so we are off by a factor of $3$-$6$ in the exponent. What the theorem shows is that the exponential spectra, as observed in \cite{mhw}, are not an accident, the decrease being always at least exponential, and that with the extra field, the noise around the frequency $0$ must be exponentially small. This is about the decrease at high frequencies, and for the modest drives used in section 8 the bound itself says nothing. The estimates were tested on small clusters, with {\tt bound.py} and {\tt harmonic.py}. For more on such bounds, see \cite{adh}, \cite{hpa}.

There is still some work to be done here, and we have the following question.

\begin{question}
What is the exact rate of exponential decrease of the fluorine spectra, driven or not, and is there a pointwise version of Theorem 7.1?
\end{question}

Theorem 7.1 is about the mass of an interval of frequencies, and passing from it to the value of the spectrum at the frequency $0$, which gives the widths, requires some regularity for this spectrum, which seems hard to prove. In addition, there is a factor of $3$-$6$ between our exponents and the numerical ones, and the dependence on the direction $n$ of the field, visible in the above numbers, remains to be understood as well.

\section{Driving the fluorine spins}

In section 6 we had to choose well the direction of the field. We will see now that the fluorine noise can be killed for basically any direction, and for all the lines at the same time, by driving the fluorine spins with a radio frequency field.

The idea is old. Rotating fields were used in \cite{lgo} for narrowing the lines of the fluorine spins themselves, in ${\rm CaF}_2$ and other crystals, and were proposed in \cite{ark} for the M\"ossbauer lines. Also, the lines of calcium-43 in ${\rm CaF}_2$, which is exactly our site, were narrowed in \cite{bre} by driving the fluorines at resonance. For the nuclear clocks, the possibility of decoupling or averaging the spins of the crystal is mentioned in \cite{der}. The effect of a detuned drive was studied in \cite{msp}, for the silver-109 nuclei in ${\rm AgF}$, whose lines were broadened in this way, by slowing down the fluorines. What we will do here is to compute the effects of such drives, for the thorium clock.

We add to the strong field $B_0n$ a weak field, rotating around $n$, at a frequency which differs by $\Delta$ from the Larmor frequency of fluorine, and of strength given by the nutation frequency $\omega_1$ that it produces. In the frame rotating with this field, the fluorine spins see a constant field, of direction $m$, and their Hamiltonian is
$$H'=H-\hbar\Omega\sum_rs^r_m\quad,\quad m=\cos\theta\,n+\sin\theta\,n'\quad,\quad\Omega=\sqrt{\omega_1^2+\Delta^2}\quad,\quad\cos\theta=\frac{\Delta}{\Omega}$$
with $n'\perp n$, and with $H$ being the Hamiltonian from section 6. We have the following result.

\begin{theorem}
Assume that the drive is strong, $\Omega>>\omega$, and keep only the leading order. Then the driven fluorines behave as in section 6, with $m$ in the place of $n$ for the spins, and with:
\begin{enumerate}
\item Their interaction multiplied by $(3\cos^2\theta-1)/2$.
\item Their slow field $X$ at the thorium site multiplied by $\cos\theta$.
\item All the widths in Theorem 6.2, in the fast regime, multiplied by
$$W(\theta)=\frac{2\cos^2\theta}{|3\cos^2\theta-1|}$$
and so the drive narrows the lines precisely when $|\Delta|<\omega_1/2$.
\end{enumerate}
\end{theorem}

\begin{proof}
The spins rotate quickly around $m$, and we can average over these rotations. The interaction in section 6 is given by the matrix $3nn^t-1$, whose average over these rotations is
$$\frac{3<m,n>^2-1}{2}\left(3mm^t-1\right)$$
because this average must be a multiple of $3mm^t-1$, and the factor comes by looking at the entry along $m$. This gives (1). Regarding (2), the average of $\sigma^r_n$ is $\cos\theta\,\sigma^r_m$, which gives the result. As for (3), multiplying the interaction by $\lambda$ amounts in multiplying the time by $\lambda$, and since the correlation functions are even, the memory integrals get divided by $|\lambda|$. By (2) they get multiplied by $\cos^2\theta$ too, and this gives the formula of $W(\theta)$. Finally, with $x=\cos^2\theta$, the condition $2x<|3x-1|$ with $x<1$ means $x<1/5$, and so $5\Delta^2<\Omega^2$, which reads $4\Delta^2<\omega_1^2$.
\end{proof}

For a single coupling constant, the factors $\cos\theta$ and $(3\cos^2\theta-1)/2$ and their effects on the variance and on the memory time are already in \cite{msp}, along with measurements.

We have tested this with {\tt drive.py}, by integrating the motion given by $H'$. Here are the ratios of memory integrals along $n=110$, with and without drive, with errors of about $2\%$:

\begin{center}
\begin{tabular}{|c|c|c|c|c|}
\hline
$\cos^2\theta$&0.1&0.2&0.5&0.8\\
\hline
formula for $W(\theta)$&0.29&1.00&2.00&1.14\\
\hline
simulation, $\Omega=6\omega$&0.31&1.17&2.22&1.15\\
\hline
simulation, $\Omega=12\omega$&0.31&1.09&2.08&1.17\\
\hline
\end{tabular}
\end{center}

Observe that the magic angle, $\cos^2\theta=1/3$, which is the best choice in \cite{lgo}, is the worst one here. Indeed, at this angle the fluorines no longer interact, and so remain frozen, with the noise being no longer fast, and with the lines having big widths, of the same type as those in section 3. What we need is the exact opposite, fluorines which move as much as possible. In particular, the best choice for the thorium clock is the resonance, $\Delta=0$, where the leading order vanishes.

So, let us look now at what remains at $\Delta=0$. Here the spins rotate around an axis $n'$ orthogonal to $n$, at the frequency $\omega_1$, and we have the following result.

\begin{theorem}
At resonance, and with the non-averaged part of the interaction still neglected, the widths are those in Theorem 6.2, with the memory integrals replaced by
$$\beta_{ij}(\omega_1)=\int_0^\infty e_{ij}(t)\cos(\omega_1t)dt$$
where $e_{ij}$ is the correlation function of $X=\sum_rK_rn\,\sigma^r_n$, for the evolution given by the averaged interaction, which has axis $n'$, and factor $-1/2$.
\end{theorem}

\begin{proof}
The averaged interaction commutes with the rotations around $n'$, so the field seen by thorium is $\cos(\omega_1t)X(t)+\sin(\omega_1t)Y(t)$, with $X,Y$ evolving under this interaction alone, and with $Y$ being obtained from $X$ by replacing $\sigma^r_n$ by $\sigma^r_l$, where $l\perp n,n'$. Consider now the half turn of all the spins around $n$. This leaves invariant the interaction, which is quadratic in $n'$, leaves invariant $X$, and changes the sign of $Y$. Thus $X,Y$ are not correlated, and this gives the result.
\end{proof}

In other words, the slow field $X$ now oscillates at the frequency $\omega_1$, and so averages to $0$, except for what comes from the motion of the fluorines at this precise frequency. Thus, what matters is the spectrum of the fluorine dynamics at $\omega_1$. As seen in section 7 such spectra decrease exponentially, and so the noise should be killed very quickly, when increasing $\omega_1$. In an integrated form, and for the exact dynamics, this is what Theorem 7.1 (2) says. Here are the results, coming from simulations with the full Hamiltonian $H'$, on the lattice $16^3$, with the values without drive being those from section 6:

\begin{center}
\begin{tabular}{|c|c|c|c|c|c|c|}
\hline
$\omega_1/2\pi$ (kHz)&0&5.2&10.4&15.7&20.9&26.1\\
\hline
$001$, along $n$&8.0&2.6&0.88&0.14&0.011&0.0006\\
\hline
$001$, across $n$&32&16&4.9&0.76&0.068&0.0047\\
\hline
$110$, along $n$&65&20&1.5&0.024&0.0003&0.0000\\
\hline
$110$, across $n$&26&7.1&0.49&0.009&0.0001&0.0000\\
\hline
$111$, along $n$&99&11&0.052&0.0001&0.0000&0.0000\\
\hline
$111$, across $n$&28&2.8&0.014&0.0000&0.0000&0.0000\\
\hline
\end{tabular}
\end{center}

In pictures, here are these memory integrals, along $n$, on a logarithmic scale:

\begin{center}
\begin{tikzpicture}[yscale=.62]
\draw[->] (0,-4)--(8.8,-4) node[right] {\small kHz}; \draw[->] (0,-4)--(0,2.7);
\foreach \x/\n in {1.5/5,3/10,4.5/15,6/20,7.5/25} {\draw (\x,-3.9)--(\x,-4.1) node[below] {\tiny $\n$};}
\foreach \y/\n in {-4/0.0001,-2/0.01,0/1,2/100} {\draw (.06,\y)--(-.06,\y) node[left] {\tiny $\n$};}
\draw[magenta,very thick] plot[mark=*,mark size=1.3pt] coordinates {(0,.903) (1.566,.421) (2.35,.225) (3.133,-.058) (4.7,-.849) (6.266,-1.943) (7.833,-3.208)};
\draw[blue,thick] plot[mark=*,mark size=1.3pt] coordinates {(0,1.813) (.783,1.617) (1.566,1.305) (2.35,.830) (3.133,.170) (4.7,-1.627) (6.266,-3.492)};
\draw[brown,thick] plot[mark=*,mark size=1.3pt] coordinates {(0,1.996) (.783,1.661) (1.566,1.027) (2.35,-.022) (3.133,-1.283) (4.7,-3.906)};
\node[magenta,right] at (6.3,1.6) {\small $n$ along $001$}; \draw[magenta,very thick] (5.7,1.6)--(6.2,1.6);
\node[blue,right] at (6.3,.8) {\small $n$ along $110$}; \draw[blue,thick] (5.7,.8)--(6.2,.8);
\node[brown,right] at (6.3,0) {\small $n$ along $111$}; \draw[brown,thick] (5.7,0)--(6.2,0);
\end{tikzpicture}
\end{center}

The approximation in Theorem 8.2 has the same shape, but is too optimistic, by factors of $1.4$-$5.3$, due to the part of the interaction which was neglected there. As for the quantum effects, we have tested them on the block of $16$ spins, with the field along $110$, with the program {\tt quantumdrive.py}. The quantum noise is always the smallest one, by $10\%$ at $5.2$ kHz, and by a factor of $5$ at $10.4$ kHz. This suggests that our values are upper estimates, although a block of $16$ spins cannot prove this.

Getting back now to thorium, we obtain the following result.

\begin{theorem}
In a strong magnetic field along $n$, and with a resonant drive of the fluorines, and to first order in the slow field, as in Theorem 6.2, the width of any clock line is at most $51\,\beta$ {\rm Hz}, with $\beta$ being the biggest eigenvalue of the matrix of memory integrals. With a drive of $20.9$ {\rm kHz}, all the widths are below
$$4\ {\rm Hz}\ ,\ 0.1\ {\rm Hz}\ ,\ 0.1\ {\rm Hz}$$
for $n$ along $001$, $110$, $111$ respectively, for the thorium nucleus in a perfect fluorine lattice, and regardless of the position of the principal axes of the electric field gradient.
\end{theorem}

\begin{proof}
By Theorem 6.2 the width is $<\beta w,w>\cdot\,94.5$ Hz, and the $2$ components of the vector $w$ have lengths at most $\max_i|a_i|$ and $\max_i|c_i|$. By Theorem 1.3, at $\eta=0.57$, these maxima are at most $0.366$ and $0.363$, for all the lines. Thus the width is at most $94.5\cdot0.729^2<51$ Hz, times the biggest eigenvalue of $\beta$. Since the trace across $n$ is twice the value in the above table, this eigenvalue is at most $0.068$ along $001$, where there is a symmetry around $n$, and is below $0.001$ in the other $2$ cases.
\end{proof}

As an illustration, for the line b and the field orthogonal to the mirror plane, as in Theorem 6.3, the widths of $18$-$44$ Hz drop to $0.4$-$1$ Hz, with a drive of $10.4$ kHz.

With widths which are so small, the effects beyond the first order must be examined too. There are $2$ of them. First, the energies $|a_*(B_0n+X)|$ and $|c_*(B_0n+X)|$ have second order terms in $X$, divided by $B_0$. Second, the noise can produce transitions, if it has frequencies equal to the splittings of the thorium doublets.

In order to compute this, let $B_*=\mu_0\mu_F/4\pi b^3=0.652$ G be our unit for the fields, and set $\alpha=\mu_NB_*/\hbar\omega=0.0951$. For $g=a,c$ consider the unit vector $u_g=g_*n/|g_*n|$, the splitting of the doublet, which is $\nu_g=2|g_*n|\mu_NB_0/\hbar\omega$, in units of $\omega$, and the matrix $M_g=g_*(1-u_gu_g^t)g_*$. Also, in the frame rotating with the drive, let $1$ be the direction of the drive, let $X=\sum_rK_rn\,\sigma^r_3$ as before, and let $Y=\sum_rK_rn\,\sigma^r_2$. With these conventions, we have:

\begin{theorem}
In a strong field $B_0n$, with a resonant drive of strength $\nu_1=\omega_1/\omega$, and away from the resonances $\nu_g=\nu_1$ and $\nu_a=\nu_c$, at distances which are big with respect to the noise and to its spectral width, the widths are $\frac\omega\pi(R_1+R_2+R_3)$, as follows:
\begin{enumerate}
\item $R_1=\alpha^2<\beta w,w>$ is the first order term, from Theorem 6.2.
\item $R_2$ is the integral over $t\geq0$ of the covariance of $\Phi(t),\Phi(0)$, with $\Phi=\Phi_a\pm\Phi_c$ and
$$\Phi_g=\frac{\alpha^2}{\nu_g^2-\nu_1^2}\left(\frac{\nu_g}2\big(<M_gX,X>+<M_gY,Y>\big)+\varepsilon\nu_1<u_g,g_*X\times g_*Y>\right)$$
where $\varepsilon=\pm1$ depends on the sense of rotation of the drive.
\item $R_3=\alpha^2\sum_g\int_0^\infty<M_gX(t),X(0)>\cos(\nu_gt)dt$ comes from the transitions.
\end{enumerate}
Here each of the $3$ effects is taken to leading order, for a fast noise.
\end{theorem}

\begin{proof}
In units of $\hbar\omega$, the energy of a doublet is $-\alpha<g_*(B_0n/B_*+X),\sigma>$. The component of $g_*X$ along $u_g$ gives $R_1$, as in the proof of Theorem 6.2. The other components are in the space orthogonal to $u_g$, where they form a vector $v=\alpha(1-u_gu_g^t)g_*X$.

(2) Due to the drive, $X$ and $Y$ rotate one into another, at the frequency $\nu_1$, so that $v$ is the sum of $2$ circular components, $v_1+iv_2=\frac12(pe^{-i\nu_1t}+qe^{i\nu_1t})$, with $p,q$ being slow. By second order perturbation theory, such a field changes the splitting of the doublet by
$$2\Phi_g=\frac12\left(\frac{|p|^2}{\nu_g-\nu_1}+\frac{|q|^2}{\nu_g+\nu_1}\right)=\frac{(|p|^2+|q|^2)\nu_g+(|p|^2-|q|^2)\nu_1}{2(\nu_g^2-\nu_1^2)}$$
up to exchanging $p,q$. But $|p|^2+|q|^2$ is $2\alpha^2$ times the sum of the $2$ scalar products in the statement, and $|p|^2-|q|^2$ is $\pm4\alpha^2$ times the mixed product there, which are slow quantities, because they do not change under the rotations of $X,Y$. The fluctuations of the energies $\pm\Phi_g$ give then $R_2$, by motional narrowing.

(3) By the golden rule, the rate of the transitions between the $2$ levels of a doublet, in each sense, is $2\alpha^2\int_0^\infty<M_gX(t),X(0)>\cos(\nu_gt)dt$, and a coherence between $2$ levels decays with half of the sum of the rates of leaving these levels.

Finally, the half turn of all the fluorine spins around the axis $1$ leaves invariant their dynamics, changes the signs of $X,Y$, and leaves invariant the quantities $\Phi_g$. Thus the noises from (1) and (2) are not correlated, and the corresponding rates add up.
\end{proof}

When the splittings are much bigger than the frequency of the drive, $\Phi_g$ is the usual second order energy, averaged over the rotation, and so $R_2$ decreases as $B_0^{-2}$. Closer to the resonance, the second order energies are amplified by the factor $\nu_g^2/(\nu_g^2-\nu_1^2)$. As for $R_3$, this is the noise at the frequency of the splitting, which for the driven fluorines is concentrated around $\nu_1$, with exponential tails.

The corrections are big when $|a_*n|$ or $|c_*n|$ is small, and the main example is the line b in the setting of Theorem 6.3, where $c_x,c_y$ are very small, while $c_z$ is big. We have computed the above quantities with the programs {\tt drivenbath.py}, {\tt drivenwidths.py} and {\tt drivenscan.py}, and we have compared the results with a direct simulation of this case, with the program {\tt driventest.py}, by integrating the evolution of the thorium doublets, with all the components of $X$, over $2$-$4$ ms. With the field along the principal axis $y$, the results for the first component of the line, with slope $a_y-c_y$, are as follows, in Hz, and for the second component they are similar:

\begin{center}
\begin{tabular}{|c|c|c|c|c|c|c|}
\hline
drive (kHz)&15.7&20.9&26.1&31.3&36.6&47.0\\
\hline
0.3 T, formula&0.35&0.49&2.2&65&(274)&1.5\\
\hline
0.3 T, direct&0.35&0.52&2.0&59&306&1.5\\
\hline
1 T, formula&0.031&0.022&0.021&0.023&0.024&0.027\\
\hline
1 T, direct&0.031&0.021&0.023&0.023&0.024&0.026\\
\hline
\end{tabular}
\end{center}

The agreement is very good, with the errors being of at most about $15\%$, over $4$ orders of magnitude. Here is the picture, with the circles being the direct simulations:

\begin{center}
\begin{tikzpicture}[yscale=.68]
\draw[->] (0,-2.2)--(8.7,-2.2) node[right] {\small drive (kHz)}; \draw[->] (0,-2.2)--(0,3.1) node[above] {\small Hz};
\foreach \x/\n in {1.3/10,2.6/20,3.9/30,5.2/40,6.5/50,7.8/60} {\draw (\x,-2.12)--(\x,-2.28) node[below] {\tiny $\n$};}
\foreach \y/\n in {-2/0.01,-1/0.1,0/1,1/10,2/100} {\draw (.06,\y)--(-.06,\y) node[left] {\tiny $\n$};}
\draw[magenta,very thick] plot coordinates {(0.676,0.995) (1.014,0.507) (1.352,0.007) (1.703,-0.377) (2.041,-0.458) (2.379,-0.416) (2.717,-0.307) (3.055,-0.120) (3.393,0.350) (3.731,1.101) (4.069,1.811) (4.407,2.305) (4.615,2.424) (4.758,2.438) (4.888,2.380) (5.096,2.242) (5.434,1.736) (5.772,1.021) (6.110,0.186) (6.786,-0.873) (7.462,-1.267) (8.151,-1.583)};
\draw[blue,thick] plot coordinates {(0.676,0.988) (1.014,0.475) (1.352,-0.148) (1.703,-0.914) (2.041,-1.514) (2.379,-1.655) (2.717,-1.659) (3.055,-1.669) (3.393,-1.672) (3.731,-1.646) (4.069,-1.643) (4.407,-1.625) (4.615,-1.628) (4.758,-1.619) (4.888,-1.622) (5.096,-1.596) (5.434,-1.596) (5.772,-1.587) (6.110,-1.572) (6.786,-1.548) (7.462,-1.489) (8.151,-1.442)};
\foreach \x/\y in {1.352/0.037,2.041/-0.452,2.717/-0.285,3.393/0.301,4.069/1.767,4.758/2.486,6.110/0.173} \draw[magenta] (\x,\y) circle (.07 and .1);
\foreach \x/\y in {1.352/-0.100,2.041/-1.507,2.717/-1.674,3.393/-1.646,4.069/-1.644,4.758/-1.627,6.110/-1.580} \draw[blue] (\x,\y) circle (.07 and .1);
\node[magenta,right] at (6.9,2.4) {\small $B_0=0.3$ T}; \draw[magenta,very thick] (6.3,2.4)--(6.8,2.4);
\node[blue,right] at (6.9,1.7) {\small $B_0=1$ T}; \draw[blue,thick] (6.3,1.7)--(6.8,1.7);
\end{tikzpicture}
\end{center}

The peak at $0.3$ T is the trap mentioned in the introduction. With a drive of $36.6$ kHz, the driven fluorines oscillate precisely at the frequency of the splitting of the ground state doublet, and keep flipping the thorium spin. This is the Hartmann-Hahn resonance \cite{hha}, and the whole benefit of the drive is lost. At the resonance, where Theorem 8.4 does not apply, only the term $R_3$ makes sense, and gives the number $274$ in the above table.

For the other lines the corrections are very small. With a drive of $20.9$ kHz, and with the field along one of the principal axes, in the setting where $z$ is along $001$, and $x,y$ are along $110$ and $1\bar10$, the widths of all the lines are as follows, in Hz, at $0.3$ T and at $1$ T, with the bigger of the values for the $2$ components being given each time:

\begin{center}
\begin{tabular}{|c|c|c|c|c|c|}
\hline
line&a&b&c&d&e\\
\hline
along $x$&0.003, 0.003&0.25, 0.015&0.002, 0.002&0.004, 0.001&0.003, 0.001\\
\hline
along $y$&0.005, 0.005&0.49, 0.022&0.011, 0.011&0.005, 0.001&0.007, 0.004\\
\hline
along $z$&0.09, 0.09&0.53, 0.53&0.03, 0.03&0.31, 0.31&0.17, 0.17\\
\hline
\end{tabular}
\end{center}

Thus, in this setting, all the widths are below $1$ Hz. We have tested these results too, by direct simulation, with the program {\tt alllines.py}, for the $5$ lines, the $3$ directions of the field, and the $2$ components. With a drive of $10.4$ kHz, where the widths are bigger, the results at $0.3$ T are as follows, in Hz, for the bigger component each time, with the first number coming from the formula, and the second one from the simulation:

\begin{center}
\begin{tabular}{|c|c|c|c|c|c|}
\hline
line&a&b&c&d&e\\
\hline
along $x$&13.6, 12.4&1.17, 1.11&9.1, 8.4&6.1, 5.6&3.3, 3.0\\
\hline
along $y$&26.5, 27.3&1.02, 1.09&59, 57&4.7, 5.0&21.8, 22.7\\
\hline
along $z$&7.4, 7.9&43, 46&2.0, 2.2&24.9, 26.7&13.7, 14.7\\
\hline
\end{tabular}
\end{center}

Here, and for the smaller components too, and at $1$ T, the agreement is of $10\%$ or better. With the drive of $20.9$ kHz, the agreement is of $6\%$ along $z$, and for the line b in all cases, while for the other lines, with the field along $x$ or $y$, the widths are so small, of about $0.01$ Hz or less, that they are comparable with the statistical errors of the simulation.

As a practical conclusion, for the line b at $0.3$ T the good drives are those of $13$-$20$ kHz, so $3$-$5$ G, or those above $50$ kHz, and at $1$ T all the drives from $15$ kHz on are good, as long as they stay away from the splittings of the doublets, by more than about $15$ kHz.

Let us also mention that:

(1) The rotating fields which are needed are quite small. The fluorine spins precess at $4.0$ kHz/G, and so the above drives of $10.4$ kHz and $20.9$ kHz correspond to rotating fields of $2.6$ G and $5.2$ G, which are of the order of the field of the fluorines themselves.

(2) By Theorem 8.1, a small detuning $\Delta$ costs a factor of $2\Delta^2/\omega_1^2$, with respect to the widths without drive. Thus, a detuning of $1$ kHz at $\omega_1/2\pi=20.9$ kHz brings back $0.5\%$ of the initial widths. This is quite a lot, when the initial width is big. In the worst case, which is the line c with the field along $y$ and the light across it, where the width without drive is $2.6$ kHz, a detuning of $0.3$ kHz, so an error of $0.07$ G on the field at the fluorine sites, gives already $1$ Hz.

(3) The drive acts on thorium too, but very far from resonance, and at $0.3$ T, where the frequency of the drive is of $12$ MHz, this shifts the lines by less than $1$ Hz. The value of $B_0$ must be chosen such that this frequency stays away from the quadrupole frequencies of thorium.

(4) The lines still move with the field $B_0$, as in section 6, and so the field must still be homogeneous and stable. What the drive removes is the noise, and not this sensitivity. We will see in section 11 that for most of the lines, this sensitivity can be removed too, by choosing well the direction of the field.

With the fluorine spins being out of the way, other things can become visible, and we have the following question.

\begin{question}
When the fluorine spins are driven, what is the next source of magnetic noise?
\end{question}

There are several candidates here. If the clock site is a pair of thorium ions, at distance $6.37$ \AA\ as in \cite{sit}, the field of the partner nucleus is of at most $14$ mG, and shifts the lines by at most $8$ Hz. The calcium-43 nuclei, which are $0.1\%$ of the calcium, give a width of about $0.7$ Hz. Here the field is a sum over rare and random sites, whose law is close to a Cauchy law \cite{wmo}, of half width $4\pi^2pAE|m|/9\sqrt3=0.64$ mG, with $p=0.00135$ being the abundance, with $A=327$ mG being the field of a calcium-43 nucleus at distance $b$, and with $E|m|=4/7$ for the spin $7/2$. These numbers, obtained with the program {\tt nextnoise.py}, show that with the fluorines driven, the thorium nuclei themselves might come next. This is the same situation as for the crystals without nuclear spins proposed in \cite{mor}, where the thorium nuclei are the main magnetic problem too. In addition, we have the paramagnetic impurities, the noise of $B_0$ itself, and the noise of the drive.

\section{The real thorium sites}

The above computations were for a thorium nucleus in a perfect fluorine lattice. This cannot be exactly true, because ${\rm Th}^{4+}$ replaces ${\rm Ca}^{2+}$, and the $2$ extra charges must be compensated, typically by $2$ extra fluorine ions in the neighborhood \cite{kaz}, \cite{tak}. The structure of the main clock site is presently under debate. In \cite{hir} this site is a pair of thorium ions, in \cite{sit} it is a pair too, at a bigger distance, and in \cite{reh} it is a single thorium ion, with $2$ nearby interstitial fluorines. A list of the possible sites, along with their symmetries, can be found in \cite{rad}.

In general, the memory integrals of the field form a matrix, $\beta_{ij}=\int_0^\infty<X_i(t)X_j(0)>dt$, which is symmetric, and is no longer a scalar. When $\beta$ is diagonal in the basis given by the principal axes of the electric field gradient, $\beta_{ij}=\delta_{ij}\beta_i$, the proof of Theorem 2.4 shows that the channels do not mix, and that in the formula of the widths, $Q_ks$ must be replaced by the following quantity:
$$\sum_i(a_i-\varepsilon_{ik}c_i)^2\beta_i$$

This is what happens for instance when the site has $2$ orthogonal mirror planes. However, many of the sites in \cite{rad}, and in particular most of the thorium pairs, have only one mirror plane. Here the situation is as follows.

\begin{theorem}
Assume that the thorium site has a mirror plane, orthogonal to the principal axis $m$, and let $j,l$ be the other $2$ principal axes. Then the $4$ channels split into $2$ pairs, $\{\sigma_j,\sigma_l\}$ and $\{\sigma_m,1\}$, and with $P_k=\sum_i(a_i-\varepsilon_{ik}c_i)^2\beta_{ii}$, the quantities replacing $Q_ks$ are
$$\frac{P_j+P_l}{2}\pm\sqrt{\left(\frac{P_j-P_l}{2}\right)^2+4\beta_{jl}^2(a_jc_l+a_lc_j)^2}$$
for the first pair, and the same numbers, with $P_m,P_0$ and $a_jc_l-a_lc_j$, for the second pair.
\end{theorem}

\begin{proof}
The mirror symmetry changes the sign of $X_j,X_l$ and not that of $X_m$, the magnetic field being an axial vector, and so $\beta_{mj}=\beta_{ml}=0$. As in the proof of Theorem 2.4, the evolution of the coherence $M$ is given, up to a factor, by the operator
$$M\to\sum_{ik}\beta_{ik}\left(a_ia_k\sigma_i\sigma_kM+c_ic_kM\sigma_i\sigma_k-2a_ic_k\sigma_iM\sigma_k\right)$$
and since $\beta$ is symmetric, in the first $2$ terms only the diagonal part of $\beta$ contributes. The diagonal part of the last term gives then the numbers $P_k$, and what is left is
$$-2\beta_{jl}(a_jc_l\sigma_jM\sigma_l+a_lc_j\sigma_lM\sigma_j)$$

But at $M=\sigma_j$ this is $-2\beta_{jl}(a_jc_l+a_lc_j)\sigma_l$, and vice versa, and at $M=1$ this is $-2i\beta_{jl}(a_jc_l-a_lc_j)\sigma_m$, up to a sign, and vice versa, with the opposite sign. Thus we have $2$ self-adjoint matrices of size $2$, whose eigenvalues are those in the statement. The formula was also checked numerically, for random parameters, with the program {\tt mirror.py}.
\end{proof}

Thus, a thorium site with a mirror plane gives up to $2$ widths for each polarization, instead of one. In practice, we would like to know how far $\beta$ is from the scalar $s=17.4$ found before. For this purpose we have considered the $3$ simplest models of a single thorium ion, in the terminology of \cite{rad}, and without any relaxation of the positions:

(1) $O_{4v}$, with $2$ interstitials at opposite positions, $(\pm1,0,0)$ in our units.

(2) $O_{3v}$, with $2$ interstitials at $90$ degrees, $(1,0,0)$ and $(0,1,0)$.

(3) $C_{3v}$, with $3$ interstitials at $(1,0,0),(0,1,0),(0,0,1)$, and no fluorine at $(\frac12,\frac12,\frac12)$.

By simulating the spins in a ball of radius $4$ around the thorium, in zero magnetic field, with the program {\tt defects.py}, we obtain the following results, with the perfect lattice being given as a control, and with $\bar s$ being the average of the diagonal entries of $\beta$:

\begin{center}
\begin{tabular}{|c|c|c|c|c|}
\hline
&perfect&$O_{4v}$&$O_{3v}$&$C_{3v}$\\
\hline
average variance&41.3&45.3&45.3&42.6\\
\hline
$\bar s$&17.6(2)&16.2(3)&16.4(2)&15.1(2)\\
\hline
change of the widths&&$-7\%$&$-6\%$&$-13\%$\\
\hline
\end{tabular}
\end{center}

This might look surprising, because the extra fluorines increase the field. However, they also make the nearby fluorines flip faster, being very close to them, and the second effect wins. The anisotropy of $\beta$ is small too, of at most about $10\%$, the biggest one being in the $C_{3v}$ case, where $\beta$ is about $13.8$ along the axis $111$, and $15.7$ across it. We conclude that the widths found in section 5 are quite robust, with respect to the extra fluorines.

In a real crystal the nearby fluorines are also displaced, by a few percent, and we discuss now this question. We first have the following result.

\begin{proposition}
When the nearest fluorines are displaced, the following happen:
\begin{enumerate}
\item The average variance of the zero field case only depends on the distances to thorium, and if these get multiplied by $1+x$, it becomes $3.36+37.93(1+x)^{-6}$.
\item The variance along $n$ in a strong field along $001$ does not depend on these distances, and if the angles with $n$ change by $\delta_r$, it increases by $19.0\sum_r\delta_r^2$, to leading order, at the ideal distances.
\end{enumerate}
\end{proposition}

\begin{proof}
Here (1) comes from $Tr(K_r^2)=6/|r|^6$, as in the proof of Proposition 3.1, and (2) comes from the computation after Proposition 6.1, with $|r|^{-6}=64/27$, and $8\cdot64/27\simeq19.0$.
\end{proof}

Thus, the magic angle survives to small displacements, with the variance along $001$ being doubled by typical angles of $0.1$ radians, or $6$ degrees. In what regards the widths, we have done some further simulations with the program {\tt defects.py}, first with the $8$ nearest fluorines displaced radially, by $\pm5\%$, and then with the relaxed $C_{3v}$ site computed in \cite{tak}, and supported there by X-ray absorption measurements, having $3$ fluorines at $2.29$ \AA\ from thorium, with angles of $71.09$ degrees between them, and the other $7$ fluorines at $2.41$ \AA. Very similar positions, with $2.30$ \AA\ and $70.8$ degrees, were found in \cite{lit}. The results, in zero magnetic field, are as follows:

\begin{center}
\begin{tabular}{|c|c|c|c|c|}
\hline
&perfect&$5\%$ closer&$5\%$ farther&relaxed $C_{3v}$\\
\hline
average variance&41.3&55.0&31.7&50.3\\
\hline
$\bar s$&17.6(2)&22.4(5)&14.0(3)&16.9(3)\\
\hline
\end{tabular}
\end{center}

Thus, the widths change by about $5\%$, when the distances change by $1\%$. For the relaxed site this effect, which is of both signs, is almost compensated by the extra fluorines, and the widths are $4\%$ below those of the perfect lattice. As a conclusion, the zero field widths found in section 5 should hold for the real sites too, with a precision of about $10\%$.

Regarding now the strong magnetic fields, with the program {\tt relaxed.py} we obtain the following memory integrals at the relaxed $C_{3v}$ site, with errors of about $5$-$15\%$, along $n$ and across $n$, with the corner which is replaced by $3$ fluorines being in the direction $111$:

\begin{center}
\begin{tabular}{|c|c|c|c|}
\hline
drive&0&10.4 kHz&20.9 kHz\\
\hline
$n$ along $001$&38, 26&3.3, 4.2&0.029, 0.056\\
\hline
$n$ along $110$&55, 27&5.2, 2.9&0.056, 0.023\\
\hline
$n$ along $1\bar10$&42, 28&2.5, 2.6&0.018, 0.029\\
\hline
\end{tabular}
\end{center}

These numbers come from a ball of radius $4$, over a finite time, and for the perfect lattice the same program gives $5.0$, $62$, $82$ without drive, instead of the values $8.0$, $65$, $99$ from section 6, where the slow tail is included. There are $3$ conclusions here. First, the magic angle along $001$ is lost at this site, because the $3$ new fluorines are not at the magic angle, and Theorem 6.4 does not apply. Second, for a field orthogonal to a mirror plane, which is the case $1\bar10$, the integral along $n$ is even smaller than for the perfect lattice, so the fluorine part of Theorem 6.3 is robust. Third, the drive still suppresses the noise, but less than for the perfect lattice, where at $20.9$ kHz the same program gives $0.0003$ along $110$, instead of $0.02$-$0.06$ here. Thus, the very small numbers in section 8 depend on the site.

We should mention however that this is only a test for the fluorines, and not for the clock site. Indeed, this site has a symmetry of order $3$, so $\eta=0$, with $z$ along $111$, and then the doublets $\pm3/2,\pm5/2$ have $g_x=g_y=0$. Thus, in a field along $1\bar10$ we have $a_*n=c_*n=0$ for the line b, and Theorem 6.2 does not apply. For the clock site we have $\eta=0.57$.

For the other sites, what matters is the position of the main axis $z$ with respect to the crystal. According to the computations in \cite{sit}, the angle between $z$ and the closest cubic axis is as follows, with $D_{01}$, $D_{200}$, $D_{211}$ being pairs of thorium ions, which are the candidates there for the sites $3$, $4$ and for the clock site:

\begin{center}
\begin{tabular}{|c|c|c|c|c|}
\hline
site&$D_{01}$&$D_{200}$&$D_{211}$&$C_{3v}$\\
\hline
angle&$0^\circ$&$13.7^\circ$&$10.7^\circ$&$54.7^\circ$\\
\hline
\end{tabular}
\end{center}

For the clock site $D_{211}$, there is a mirror plane, which is a $110$ plane of the crystal, and which contains the axis $z$, because otherwise $z$ would be orthogonal to this plane, and so at $45$ degrees from the cubic axes. Thus Theorem 6.3 applies, and the line b should become $20$-$50$ times narrower, in a strong magnetic field orthogonal to this plane. In a crystal there are $24$ orientations of this site, and for a field along $110$, this concerns $4$ of them, so $1/6$ of the sites. As for the single ion models of the clock site, with $2$ interstitials at $90$ degrees \cite{reh}, if the relaxed positions keep the $2$ mirror planes of $O_{3v}$, which are a $110$ plane and a $001$ plane, then at least one of these planes contains $z$, and Theorem 6.3, or the remark (4) after it, applies too.

Finally, for the site $D_{01}$, where $z$ is exactly a cubic axis, we are in the situation of Theorem 6.4, but with a different value of $\eta$.

As a conclusion to all this, we are left with the following question.

\begin{question}
What are the widths, in a strong magnetic field, for the real clock site, with its relaxed positions?
\end{question}

Here the relaxed positions of the fluorines are needed, and these depend on the model, as explained above. Conversely, the splitting of the lines in a magnetic field, for which Theorem 6.2 gives explicit formulas, only depends on the directions of the $3$ principal axes, and measuring it would give these directions, and so could be used in order to find out which model is the good one. The special directions discussed in section 11 can be used in the same way.

\section{Hopping fluorines and permutations}

We discuss now the other main thorium site, the one with the unsplit line. According to \cite{the}, \cite{sit}, here we have a thorium ion with $10$ fluorine neighbors, as in the $C_{3v}$ model above, namely $7$ corners of the cube, plus $3$ interstitials around the missing corner, and this complex hops, with the missing corner moving along the edges of the cube. At room temperature the electric field gradient averages to $0$, and there is a single line.

Let us describe these hops. The missing corner is $v/2$, with $v\in\{\pm1\}^3$, and the interstitials are at $v_ie_i$, with $i=1,2,3$. In a hop along the axis $i$, the interstitial $v_ie_i$ moves to the corner $v/2$, and the corner $v'/2$, where $v'$ is obtained from $v$ by changing the sign of $v_i$, moves to the interstitial position $-v_ie_i$:

\begin{center}
\begin{tikzpicture}[scale=.95]
\foreach \s in {0,6.4} {\begin{scope}[shift={(\s,0)}]\draw[blue!50] (0,0) rectangle (2,2); \draw[blue!50] (.9,.55) rectangle (2.9,2.55);
\foreach \x in {0,2} \foreach \y in {0,2} \draw[blue!50] (\x,\y)--++(.9,.55); \fill[magenta] (1.45,1.275) circle (.13);
\foreach \x/\y in {0/0,2/0,.9/.55,2.9/.55,.9/2.55,2.9/2.55} \fill[blue!60] (\x,\y) circle (.08);
\fill[brown] (1.45,3.25) circle (.1); \fill[brown] (.55,.72) circle (.1);\end{scope}}
\fill[blue!60] (0,2) circle (.08); \draw[brown] (2,2) circle (.1); \fill[brown] (3.45,1.275) circle (.1);
\draw[->,very thick,magenta] (3.35,1.4)--(2.13,1.95); \draw[->,very thick,magenta] (-.05,1.88)--(-.5,1.4);
\fill[blue!60] (8.4,2) circle (.08); \draw[brown] (6.4,2) circle (.1); \fill[brown] (5.85,1.275) circle (.1);
\draw[->,thick] (4.1,1.275)--(5.2,1.275); \node at (4.65,1.55) {\small hop};
\end{tikzpicture}
\end{center}

This rule, telling us which fluorine goes where, is an assumption, because the positions alone do not determine it. It is the natural one, with $8$ of the $10$ fluorines staying at their places, and with the other $2$ moving each by $\sqrt3b/2$, which is the minimum possible, for the sum of the squares of the displacements. We will discuss the other rules later.

The point now is that after several hops, the missing corner can come back to its initial position, with the fluorines being permuted. The simplest such travel is around a face of the cube, and here the computation is as follows.

\begin{proposition}
When the missing corner travels around a face of the cube, via $4$ hops, the fluorines are permuted by a $5$-cycle, which involves the $3$ other corners of the face, and the $2$ interstitials corresponding to the directions of the face.
\end{proposition}

\begin{proof}
Assume that the missing corner is $+++$, denote by $X,Y,Z$ the interstitials at $e_1,e_2,e_3$, and by $X',Y',Z'$ those at $-e_1,-e_2,-e_3$, and consider the hops along $x,y,x,y$. These hops move the fluorines as follows:
$$X\to+++\ ,\ -++\to X'\qquad\qquad Y\to-++\ ,\ --+\to Y'$$
$$X'\to--+\ ,\ +-+\to X\qquad\qquad Y'\to+-+\ ,\ +++\to Y$$

By following each fluorine, we obtain the following permutation, with the other $5$ fluorines being fixed:
$$X\to Y\to-++\to--+\to+-+\to X$$

Thus, we have indeed a $5$-cycle, as in the statement, and by symmetry the same happens for the other faces, and for the other initial positions.
\end{proof}

We can now compute the whole group of permutations, as follows.

\begin{theorem}
The permutations of the $10$ nearby fluorines, obtained when the missing corner travels along the edges of the cube, and comes back to its initial position, form the alternating group $A_{10}$.
\end{theorem}

\begin{proof}
We denote by $G\subset S_{10}$ the group in question, with initial position $+++$.

(1) The surface of the cube being simply connected, any closed path is a product of paths of the following type: go to a face, travel around it, and come back by the same way. By Proposition 10.1 each such path gives a $5$-cycle, which is an even permutation, and so $G\subset A_{10}$.

(2) The group $G$ is transitive. Indeed, the travels around the $3$ faces containing $+++$ give $5$-cycles with supports
$$\{X,Y,-++,--+,+-+\}\ ,\ \{Y,Z,+-+,+--,++-\}\ ,\ \{Z,X,++-,-+-,-++\}$$
which intersect, and whose union misses only the corner $---$. But this corner is moved too, for instance by going to $-++$, traveling around the face $x=-1$, and coming back.

(3) The group $G$ is primitive. Indeed, assume that we have a partition of the $10$ fluorines into blocks, of size $2$ or $5$, preserved by $G$. A $5$-cycle $g\in G$ cannot permute nontrivially $5$ blocks of size $2$, because it would have no fixed point, and cannot preserve each of them either, because its order is $5$. Thus there are $2$ blocks of size $5$, each of them preserved by $g$, whose order is odd, and so the support of $g$ is one of the blocks. But this must hold for all the $3$ supports in (2), which are distinct and intersect, contradiction.

(4) By a classical theorem of Jordan \cite{jor}, \cite{wie}, a primitive subgroup of $S_n$ containing a $p$-cycle, with $p\leq n-3$ prime, contains $A_n$. With $n=10$ and $p=5$ this gives $A_{10}\subset G$.
\end{proof}

As a check, we have computed the order of this group, which is $10!/2$, with the program {\tt permutations.py}, and the above $5$-cycles were checked with the program {\tt faces.py}.

In particular, this group is $2$-transitive, so in the long run each of the fluorines visits all the possible positions, independently of the others, as much as possible. As a consequence:

\begin{proposition}
In the long run, each of the $10$ fluorines spends a fraction $7/80$ of its time at each of the $8$ corners, and a fraction $1/20$ at each of the $6$ interstitial positions. As a consequence, the average of its magnetic coupling $K_r$ to the thorium nucleus is $0$, and the average of the coupling $K_{r-r'}$ between any $2$ of these fluorines is $0$ too.
\end{proposition}

\begin{proof}
The position of a fluorine, together with that of the missing corner, form a Markov chain on $8\times10=80$ states. The rates being symmetric, and the chain being irreducible, the invariant measure is uniform. Each corner is occupied by our fluorine in $7$ states, and each interstitial position in $4$ states, and this gives the first assertion. The uniform measure being invariant under the symmetries of the cube, the average of $K_r$ commutes with these symmetries, so is scalar, and its trace is $0$. The same argument applies to pairs of fluorines, by using the $2$-transitivity.
\end{proof}

Let us discuss now the other hopping rules. If we still want $8$ of the $10$ fluorines to stay at their places, at each hop, there is only one other possibility, and the situation is as follows.

\begin{theorem}
There are $2$ hopping rules where $8$ fluorines stay at their places, namely the above one, and the one where the interstitial $v_ie_i$ moves to $-v_ie_i$, and the corner $v'/2$ moves to $v/2$.
\begin{enumerate}
\item For the first rule the group is $A_{10}$, and the average couplings are $0$.
\item For the second rule the interstitials stay on their axes, and the group is $A_7$, permuting the other $7$ fluorines. The average couplings are $0$ for these $7$ fluorines, and are those of the static positions, with eigenvalues $2,-1,-1$, for the $3$ interstitials.
\item If both types of hops happen, the group is $S_{10}$, and the average couplings are $0$.
\end{enumerate}
\end{theorem}

\begin{proof}
The positions which disappear are $v_ie_i$ and $v'/2$, and those which appear are $v/2$ and $-v_ie_i$, and so we have $2$ bijections. The assertion (1) was proved above.

(2) The first assertion is clear. The other $7$ fluorines move as in the puzzles with sliding pieces and one hole, played on the graph formed by the edges of the cube. Since this graph is bipartite, we obtain the group $A_7$, by a theorem of Wilson \cite{wil}. Each of these $7$ fluorines spends the same time at each corner, and so has average coupling $0$, by symmetry. As for the interstitials, we have $K_{e_i}=K_{-e_i}$, and this coupling has eigenvalues $2,-1,-1$.

(3) Here we assume that both types of hops are possible along each edge. The group contains $A_{10}$, by (1). Also, a hop of the first type, followed by the hop back of the second type, exchanges $2$ fluorines, and so the group is $S_{10}$.
\end{proof}

All this was checked with the program {\tt hoprules.py}, which computes the groups, and the average couplings. Thus, what matters is that the hops of the first type happen, even if not always, quickly enough with respect to the fluorine spins. We will be back to such mixtures.

Going back now to our usual rule, we can see here a phenomenon of the same type as the averaging of the electric field gradient. However, the magnetic averaging needs much slower hops, because the magnetic effects are much slower. To be more precise, we have the following result.

\begin{theorem}
Assume that the hops along each of the $3$ axes happen with rate $k$. Then the couplings of the $10$ fluorines have variance $1058/27$, and when $k$ is big, they contribute to the memory integral $s$ with
$$s'=\frac{520544}{3915}\cdot\frac\omega k$$
with $\omega=3.28\times10^4\ {\rm s}^{-1}$ being as before. This is equal to the static value $s=17.4$ at $k=2.5\times10^5\ {\rm s}^{-1}$.
\end{theorem}

\begin{proof}
The variance, per axis, is $\frac{10}{3}$ times the average of $Tr(K_r^2)=6/|r|^6$, and so is
$$\frac{10}{3}\left(\frac{7}{10}\cdot\frac{6\cdot64}{27}+\frac{3}{10}\cdot6\right)=\frac{1058}{27}$$

Regarding the memory integral, when the hops are much faster than the spins, the spins can be regarded as being constant, and $s'=\frac{10}{3}\int_0^\infty E(Tr(K(t)K(0)))dt$, for a single fluorine. But this integral equals $\frac\omega kE(Tr(KG^{-1}K))$, in our time units, with $G$ being minus the generator of the Markov chain, at $k=1$, which is a $80\times80$ matrix with integer entries, invertible on the functions having average $0$. The couplings at the corners being off-diagonal, and those at the interstitials being diagonal, everything is rational, and the exact computation, with the program {\tt permutations.py}, gives the number in the statement.
\end{proof}

With the rate $k=2.6\times10^{12}\,e^{-E/k_BT}\ {\rm s}^{-1}$, $E=132$ meV, found in \cite{the}, we have $k=1.4\times10^{10}\ {\rm s}^{-1}$ at room temperature, and $s'$ is negligible, of order $10^{-4}$. The value $k=2.5\times10^5\ {\rm s}^{-1}$ corresponds to a temperature of $95$ K, which is an order of magnitude only, since at this value the hops are as slow as the spins, and the formula of $s'$ is no longer valid. This is to be compared with the temperature of about $110$ K, below which the electric quadrupole structure of this site is seen to be frozen \cite{the}.

So, at room temperature the $10$ nearby fluorines have no effect on the thorium nucleus, and only those further away count. These have variance $41.29-37.93=3.36$, and for their memory, we must take into account the fact that they interact with the $10$ hopping fluorines too, via averaged couplings. By simulating this model, with the program {\tt defects.py}, on balls of radius $4$ and $5$, we obtain:
$$s=1.35(5)$$

\begin{proposition}
With hopping fluorines, as above, at room temperature, the width of the unsplit line due to the fluorine spins, taken alone, is of about $0.10$ {\rm kHz}, instead of $1.34$ {\rm kHz}.
\end{proposition}

\begin{proof}
This follows from Proposition 2.5, which applies, since the averaged couplings have cubic symmetry, with $Q=0.81$, and with $s=1.35$ instead of $s=17.4$.
\end{proof}

The measured width of this line is of about $1$ MHz at room temperature, and decreases when heating \cite{the}, this being the remaining effect of the hops on the electric quadrupole energy, which is inversely proportional to $k$. Our result shows that, when going in this direction, the fluorine spins will not be an obstacle before the level of $0.1$ kHz.

For the second hopping rule in Theorem 10.4, taken alone, the same simulation, with the $3$ interstitials keeping their couplings, and on a ball of radius $4$, gives $s=4.9(2)$, and so a width of $0.37$ kHz. Thus, the fluorine width of the unsplit line, if measured one day, could distinguish between the $2$ pure rules.

In the case of a mixture, where at each hop the first rule is chosen with probability $r>0$, the average couplings are $0$, and the width in the limit of fast hops is the one in Proposition 10.6, whatever the value of $r$ is. The correction in Theorem 10.5 can be computed as well, by the same method, and is $s'=C(r)\omega/k$, with:
$$C(r)=\frac{18}{5}+\frac6r+\frac{16}{27}\cdot\frac{1819r^2-1408r-6448}{37r^2-26r-40}$$

This was checked with the program {\tt hopmix.py}. Here is the picture of this function:

\begin{center}
\begin{tikzpicture}[yscale=.85]
\draw[->] (0,0)--(8.6,0) node[right] {\small $r$}; \draw[->] (0,0)--(0,4) node[above] {\small $C(r)$};
\foreach \x/\n in {2/0.25,4/0.5,6/0.75,8/1} {\draw (\x,.06)--(\x,-.06) node[below] {\tiny $\n$};}
\foreach \y/\n in {.364/100,1.273/150,2.182/200,3.091/250} {\draw (.06,\y)--(-.06,\y) node[left] {\tiny $\n$};}
\draw[gray,dashed] (0,.963)--(8,.963); \draw[gray,dashed] (1.249,0)--(1.249,.963); \draw[gray,dashed] (4.266,0)--(4.266,.476);
\draw[magenta,very thick] plot[smooth] coordinates {(0.248,3.845) (0.327,2.990) (0.406,2.465) (0.485,2.109) (0.563,1.851) (0.642,1.656) (0.721,1.502) (0.800,1.378) (0.960,1.187) (1.280,0.945) (1.600,0.797) (1.920,0.697) (2.240,0.627) (2.560,0.576) (2.880,0.538) (3.200,0.511) (3.520,0.493) (3.840,0.482) (4.160,0.477) (4.480,0.478) (4.800,0.484) (5.120,0.497) (5.440,0.515) (5.760,0.539) (6.080,0.570) (6.400,0.608) (6.720,0.655) (7.040,0.711) (7.360,0.780) (7.680,0.862) (8.000,0.963)};
\fill[blue] (1.249,.963) circle (.07 and .082); \fill[blue] (8,.963) circle (.07 and .082); \fill[brown] (4.266,.476) circle (.07 and .082);
\end{tikzpicture}
\end{center}

At $r=1$ we recover the number in Theorem 10.5, but the minimum is at $r\simeq0.53$, and the same value as for $r=1$ is taken again at $r\simeq0.156$. Thus, for a mixture the width cannot tell us which fluorine goes where, unless $r$ is very small, with $C(r)\simeq6/r$.

\section{Back to the nuclear clock}

We have seen that the noise of the fluorine spins can be basically removed, by driving them. In this section we discuss $3$ practical questions. What remains after this, how can the fluorine widths be seen, in the presence of the big electric widths, and what to measure first.

Regarding the first question, the main problem is the sensitivity to the field $B_0$ itself. By Theorem 6.2 the components of a clock line move with the size of this field, by tens or hundreds of Hz/G. However, for certain directions there is a way out, as follows.

\begin{theorem}
Assume that the numbers $a_i^2-c_i^2$, with $i=x,y,z$, are nonzero, and do not have all the same sign.
\begin{enumerate}
\item The directions $n$ satisfying $|a_*n|=|c_*n|$ form a quadratic cone, and for a strong field along such a direction, $2$ of the $4$ components of the line stay at the zero field position, to first order, regardless of the size of the field.
\item The fluorine width of these components is given by Theorem 6.2, with a vector $w$ which is orthogonal to $n$. In particular, the slow noise along $n$ does not contribute.
\item At $\eta=0.57$, with the present values of the moments, such a cone exists for the lines {\rm a,c,d,e}, and does not exist for the line {\rm b}.
\end{enumerate}
\end{theorem}

\begin{proof}
Here (1) is clear from Theorem 6.2, the equation of the cone being $\sum_i(a_i^2-c_i^2)n_i^2=0$, and the components being those with shifts $\pm(|a_*n|-|c_*n|)\mu_NB_0$. Regarding (2), for these components we have $w_i=a_i^2n_i/|a_*n|-c_i^2n_i/|c_*n|$, and so
$$<w,n>=|a_*n|-|c_*n|=0$$
as claimed. As for (3), the numbers $a_i^2-c_i^2$ for $i=x,y,z$ are $0.014,0.084,-0.022$ for the line a, then $0.026,-0.011,0.011$ for the line c, then $-0.012,-0.010,0.098$ for the line d, then $-0.0004,-0.106,0.132$ for the line e, and $0.0055,0.0038,0.0019$ for the line b. In this latter case the last number is smaller than its error, coming from the nuclear moments. If negative, this would give a narrow cone around the axis $z$.
\end{proof}

Here is the picture, showing the slope $|a_*n|-|c_*n|$, for the field $n$ moving from the axis $z$ to the axis $x$, for the lines a,b,d, and from the axis $z$ to the axis $y$, for the lines c,e:

\begin{center}
\begin{tikzpicture}[yscale=.8]
\draw[->] (0,0)--(8.6,0) node[right] {\small angle with $z$}; \draw[->] (0,-2.2)--(0,2.9) node[above] {\small Hz/G};
\foreach \x/\n in {2.667/30,5.333/60,8/90} {\draw (\x,.07)--(\x,-.07); \node[below] at (\x,-2.1) {\tiny $\n^\circ$}; \draw[gray!40] (\x,-2.1)--(\x,2.5);}
\foreach \y/\n in {-2/-200,-1/-100,0/0,1/100,2/200} {\draw (.06,\y)--(-.06,\y) node[left] {\tiny $\n$};}
\draw[magenta,very thick] plot[smooth] coordinates {(0.000,-0.567) (0.444,-0.559) (0.889,-0.537) (1.333,-0.502) (1.778,-0.454) (2.222,-0.396) (2.667,-0.330) (3.111,-0.258) (3.556,-0.182) (4.000,-0.105) (4.444,-0.028) (4.889,0.046) (5.333,0.116) (5.778,0.179) (6.222,0.234) (6.667,0.279) (7.111,0.312) (7.556,0.332) (8.000,0.339)};
\draw[blue,thick] plot[smooth] coordinates {(0.000,0.524) (0.444,0.482) (0.889,0.396) (1.333,0.309) (1.778,0.233) (2.222,0.169) (2.667,0.116) (3.111,0.071) (3.556,0.032) (4.000,-0.001) (4.444,-0.029) (4.889,-0.053) (5.333,-0.074) (5.778,-0.091) (6.222,-0.105) (6.667,-0.116) (7.111,-0.123) (7.556,-0.128) (8.000,-0.129)};
\draw[brown,thick] plot[smooth] coordinates {(0.000,1.354) (0.444,1.347) (0.889,1.325) (1.333,1.288) (1.778,1.236) (2.222,1.170) (2.667,1.090) (3.111,0.997) (3.556,0.890) (4.000,0.771) (4.444,0.640) (4.889,0.498) (5.333,0.346) (5.778,0.187) (6.222,0.023) (6.667,-0.138) (7.111,-0.286) (7.556,-0.398) (8.000,-0.442)};
\draw[blue,thick,dashed] plot[smooth] coordinates {(0.000,2.445) (0.444,2.371) (0.889,2.193) (1.333,1.962) (1.778,1.702) (2.222,1.422) (2.667,1.128) (3.111,0.823) (3.556,0.512) (4.000,0.197) (4.444,-0.119) (4.889,-0.433) (5.333,-0.740) (5.778,-1.039) (6.222,-1.323) (6.667,-1.586) (7.111,-1.814) (7.556,-1.984) (8.000,-2.050)};
\draw[magenta,very thick,dashed] plot[smooth] coordinates {(0.000,0.020) (0.444,0.020) (0.889,0.021) (1.333,0.023) (1.778,0.025) (2.222,0.029) (2.667,0.033) (3.111,0.039) (3.556,0.046) (4.000,0.054) (4.444,0.064) (4.889,0.077) (5.333,0.093) (5.778,0.115) (6.222,0.144) (6.667,0.188) (7.111,0.255) (7.556,0.365) (8.000,0.496)};
\node[magenta] at (.9,-.8) {\small a}; \node[blue] at (.35,.78) {\small c}; \node[brown] at (.35,1.58) {\small d}; \node[blue] at (.7,2.5) {\small e}; \node[magenta] at (8.25,.55) {\small b};
\end{tikzpicture}
\end{center}

What we gain is that the line no longer depends on the size of $B_0$, which in practice follows the current in the magnet, and its fluctuations. What remains is the sensitivity to the small fields orthogonal to $n$, or in other words, to the direction of the field, with slope $|w|\mu_N/h$. Such special fields are well-known, and very useful, for the rare earth ions in crystals, see \cite{fsl}. There, the sensitivity even vanishes in all the directions.

There are second order effects too, coming from the mixing of the doublets by the field. We have computed them with the program {\tt conetest.py}, by diagonalizing exactly the matrices of size $6$ and $4$, and for the same lines we have also simulated directly the fluorine widths, as in section 8. At $0.3$ T, with $z$ along $001$ and $x,y$ along $110$ and $1\bar10$, and with $n$ in the plane $xz$ for the lines a,d, and in the plane $yz$ for the lines c,e, the results are as follows:

\begin{center}
\begin{tabular}{|c|c|c|c|c|}
\hline
line&a&c&d&e\\
\hline
angle between $n$ and $z$&$51.9^\circ$&$44.9^\circ$&$70.7^\circ$&$48.1^\circ$\\
\hline
strength of the $2$ components, out of the line&0.20&0.05&0.15&0.47\\
\hline
slope of the other $2$ components (Hz/G)&$\pm238$&$\pm359$&$\pm213$&$\pm378$\\
\hline
slope of our $2$ components, exact (Hz/G)&$-0.98$&$-0.02$&0.29&0.49\\
\hline
distance between our $2$ components (Hz)&1.3&0.7&1.6&0.7\\
\hline
transverse slope, $|w|\mu_N/h$ (Hz/G)&86&35&187&362\\
\hline
fluorine width, no drive (Hz)&27&4.4&225&515\\
\hline
fluorine width, drive of $10.4$ kHz (Hz)&0.01&0.007&1.0&0.4\\
\hline
\end{tabular}
\end{center}

Thus, the slopes drop by a factor of $200$ or more, and in addition, by tilting the field by less than $1^\circ$, the slope of one of the $2$ components becomes exactly $0$. The errors on the nuclear moments change the above angles by up to $3^\circ$ for the line a, by about $1^\circ$ for the lines d,e, and by more than $10^\circ$ for the line c, where $|a_y|,|c_y|$ are equal up to $5\%$, so that the cone is not well determined. In practice, these angles must be found by experiment, and their values would then give the ratio $|\mu_e/\mu_g|$, with a good precision.

The line a looks particularly interesting, because the above direction is at only $3^\circ$ from the cubic axis $111$, and because the fluorine width is small there, even without drive. The price to pay is the strength, of $20\%$ of that of this line, and so $3.6\%$ of the total.

The $2$ components in question have the same frequency, up to about $1$ Hz, as shown in the table, and this has a consequence on the transitions, which are not covered by Theorem 8.4, due to $\nu_a=\nu_c$. Indeed, the noise at this frequency can flip both the spins at the same time, and so transforms one component into the other. In the limit where the distance is negligible, the rate $R_3$ must be replaced by $R_3\pm|z|$, with
$$z=\alpha^2\sum_{ij}(d_a)_iS_{ij}(\bar d_c)_j\quad,\quad d_g=g_*(e_g-ie_g')$$
where $S_{ij}$ is the integral of the correlations of $X$, at the frequency $\nu_a=\nu_c$, and where $e_g,e_g',u_g$ is an oriented orthonormal basis. For an isotropic noise the ratio $|z|/R_3$ is $0.22,0.13,0.62,0.03$ for the lines a,c,d,e, as computed with the program {\tt pairs.py}. In practice, in the presence of the drive, $R_3$ is negligible here, because the splittings are of about $0.6$ MHz or more.

Observe that in the above table we have given a single strength for each cone. This is because of the following fact, which comes from our results on the $g$-factors, and which holds for any multipole order, and so for the small electric quadrupole part of the transition too.

\begin{theorem}
For isotropic unpolarized light, and a strong field along $n$, the strength of the $2$ components with shifts $\pm(|a_*n|-|c_*n|)\mu_NB_0$, as a fraction of the whole line, is
$$\frac12\left(1+\lambda r+\frac\mu r\right)\quad,\quad r=\frac{|a_*n|}{|c_*n|}$$
with $\lambda,\mu$ depending only on the line. In particular, this strength is constant on each of the cones in Theorem 11.1, where $r=1$. The same holds for the transitions of any multipole order, between any $2$ quadrupole doublets having the same axes and the same $\eta$.
\end{theorem}

\begin{proof}
Let $k$ be the multipole order, with $k=1$ in our case, and let $P$ be the projection of the tensor product of the $2$ spin spaces on the part of total spin $k$. By using the time reversal for the second space, the strength of the transition between $2$ states $\psi',\psi$ is proportional to $<P(\psi'\otimes\widetilde\psi),\psi'\otimes\widetilde\psi>$, with $\widetilde\psi$ being the time reversal of $\psi$. Let $Q$ be the compression of $P$ to the tensor product of our $2$ doublets. Since $P$ commutes with the half turns, $Q$ commutes with the matrices $\sigma_i\otimes\sigma_i$, and so is of the following form:
$$Q=q_0+\sum_iq_i\sigma_i\otimes\sigma_i$$

In our field the states of the doublets have their spins along $\pm u$ and $\pm v$, with $u=a_*n/|a_*n|$ and $v=c_*n/|c_*n|$, and the time reversal changes the sign of $v$. Thus, our fraction is as follows:
$$\frac12\left(1-\sum_i\frac{q_i}{q_0}u_iv_i\right)=\frac12-\frac{1}{2q_0|a_*n||c_*n|}\sum_iq_ia_ic_in_i^2$$

So, it is enough to prove that the vector $(q_ia_ic_i)$ is a linear combination of the vectors $(a_i^2)$ and $(c_i^2)$. For this purpose, we use the vectors $d',d$ from the proofs of Theorem 1.5 and Theorem 2.6, which only have components with $m\geq1/2$, in the basis given by $N$. The vector $d'\otimes d$ has then only components with total weight $\geq1$, and since $P$ preserves the total weight, and the product of our bilinear forms pairs the weight $m$ with the weight $-m$, we have $(d'\otimes d,P(d'\otimes d))=0$. In terms of $Q$, and by using $[d',d']=[d,d]=0$, this reads:
$$\sum_iq_ib_i'b_i=0\quad,\quad b_i'=[d',\sigma_id']\quad,\quad b_i=[d,\sigma_id]$$

But we know that the vectors $(a_ib_i')$ and $(c_ib_i)$ are proportional to $(N_i)$, and so we have $\sum_iq_iN_i^2/a_ic_i=0$. Now by Theorem 1.5 the vectors $(1/a_i^2)$ and $(1/c_i^2)$ are orthogonal to $(N_i^2)$, and it follows that the vector product of $(a_i^2)$ and $(c_i^2)$ is generically proportional to $(N_i^2/a_i^2c_i^2)$. Thus $(q_ia_ic_i)$ is orthogonal to this vector product, as desired, and the remaining cases follow by continuity.
\end{proof}

This was checked with the program {\tt multipoles.py}, for various spins, and all the multipole orders. For the clock lines, what we have here is a simple test of the doublet picture, with the strength depending on the direction of the field only via the ratio of splittings $r$.

Let us discuss now our second question, namely how the fluorine widths can be seen. At the level of the clock lines, these are hidden for the moment by the electric widths, and by the width of the lasers. However, the thorium nuclei have other lines too, namely the quadrupole resonance lines, between the doublets of the ground state, or between those of the isomer, which can be excited with radio frequency fields. Such lines were suggested in \cite{dec}, as a way of measuring the electric field gradient. With the notations for doublets from section 1, we have:

\begin{theorem}
For the transitions between $2$ doublets of the same nuclear state, the results in section 2 hold, with $a_i,c_i$ being the magnetic parameters of these doublets. At $\eta=0.57$, the fluorine widths, for the $3$ polarizations of the radio frequency field, are as follows, in Hz:
\begin{center}
\begin{tabular}{|c|c|c|c|c|}
\hline
transition&frequency&$x$&$y$&$z$\\
\hline
ground state, $\lambda_1$-$\lambda_2$&$159$ {\rm MHz}&112&440&235\\
\hline
ground state, $\lambda_2$-$\lambda_3$&$230$ {\rm MHz}&96&110&552\\
\hline
ground state, $\lambda_1$-$\lambda_3$&$389$ {\rm MHz}&469&456&368\\
\hline
isomer&$243$ {\rm MHz}&226&441&585\\
\hline
\end{tabular}
\end{center}
with the frequencies being those for the gradient measured in \cite{hig}, at room temperature.
\end{theorem}

\begin{proof}
The radio frequency field acts via the matrices $I_k=\sigma_k\otimes G_k$ from Proposition 1.1, whose compressions to the $2$ doublets in question are multiples of $\sigma_k$. Thus Theorem 2.1 holds, and the proofs of Theorem 2.3 and Theorem 2.4 did not use anything else. The numbers were obtained with the programs {\tt resonance.py} and {\tt pulses.py}, by using Theorem 1.3 and Theorem 4.1, with $s=17.4$. At $150$ K, where $\eta=0.59$, the frequencies are bigger by $1$-$3\%$, and the widths change by at most $5$ Hz.
\end{proof}

These lines have a number of advantages. The widths inside the ground state only depend on the moment $\mu_g$, which is known up to $2\%$, and on $s$, so that measuring them means measuring $s$. Also, for the line at $230$ MHz the widths for the polarizations $x$ and $z$ differ by a factor of $5.7$, which does not depend on $s$, or on the moments, and this would test the Pauli channels.

These lines are broadened too by the variations of the electric field gradient, and so the widths must be measured by using echoes \cite{hah}. We have here the following result.

\begin{proposition}
Consider a coherence $\sigma_k$ between $2$ doublets, and apply at the time $t/2$ a pulse along the axis $k$, which exchanges the $2$ doublets. Then at the time $t$ the static electric phases cancel, and to second order in the magnetic field, whose correlation function is denoted $C$, the signals without pulse and with pulse are
$$e^{-gF(t)}\quad,\quad e^{-g(4F(t/2)-F(t))}\quad,\quad F(t)=\int_0^t(t-u)C(u)du$$
with the same constant $g$. In particular, with $\beta=\int_0^\infty C(u)du$ and $\delta=\int_0^\infty uC(u)du$, when this latter integral converges, the exponents are $g(\beta t-\delta)$ and $g(\beta t-3\delta)$, for $t$ big, and so the $2$ signals decay with the same rate.
\end{proposition}

\begin{proof}
The pulse transforms the coherence $M$ into $\sigma_kM^*\sigma_k$, up to a phase. Thus it preserves $\sigma_k$, and conjugates the static phases. Regarding now the magnetic field, the first order terms, which are of the form $-i(A-\sigma_kC'\sigma_k)\sigma_k$, with $A=\sum_ia_iB_i\sigma_i$ and $C'=\sum_ic_iB_i\sigma_i$, change their sign. So, in the second order computation from the proof of Theorem 2.4, the pairs of times which are on the same side of the pulse contribute as before, and those on different sides contribute with the opposite sign. But these contributions are $2F(t/2)$ and $F(t)-2F(t/2)$, and the difference is $4F(t/2)-F(t)$, as claimed. Finally, for $t$ big we have $F(t)=\beta t-\delta+o(1)$, and so $4F(t/2)-F(t)=\beta t-3\delta+o(1)$.
\end{proof}

For the tails of type $C(t)\simeq At^{-3/2}$ found in section 6 the situation is similar, with the exponent changing from $\beta t-4A\sqrt t$ to $\beta t-4(2\sqrt2-1)A\sqrt t$. We have also tested the above results directly, with the program {\tt echotest.py}, for the $12$ channels from Theorem 11.3, in zero field, and up to $1.2$ ms, and the signals found agree with the formulas up to $0.01$. Here is the picture for the line at $230$ MHz, with the curves being the formulas for the echoes, and the circles being the simulations:

\begin{center}
\begin{tikzpicture}
\draw[->] (0,0)--(8.6,0) node[right] {\small ms}; \draw[->] (0,0)--(0,3.5);
\foreach \x/\n in {1.639/0.25,3.279/0.5,4.918/0.75,6.557/1,8.197/1.25} {\draw (\x,.05)--(\x,-.05) node[below] {\tiny $\n$};} \draw (.05,3)--(-.05,3) node[left] {\tiny $1$};
\draw[magenta,very thick] plot[smooth] coordinates {(0.000,3.000) (0.200,2.978) (0.400,2.959) (0.600,2.938) (0.799,2.913) (0.999,2.887) (1.199,2.861) (1.399,2.834) (1.599,2.809) (1.799,2.783) (1.998,2.757) (2.198,2.732) (2.398,2.707) (2.598,2.683) (2.798,2.658) (2.998,2.634) (3.197,2.610) (3.397,2.586) (3.597,2.562) (3.797,2.539) (3.997,2.516) (4.197,2.493) (4.396,2.470) (4.596,2.447) (4.796,2.425) (4.996,2.403) (5.196,2.381) (5.396,2.359) (5.595,2.338) (5.795,2.316) (5.995,2.295) (6.195,2.274) (6.395,2.253) (6.595,2.233) (6.794,2.212) (6.994,2.192) (7.194,2.172) (7.394,2.152) (7.594,2.133) (7.794,2.113) (7.993,2.094) (8.193,2.075)};
\foreach \x/\y in {0.999/2.888,1.998/2.760,3.997/2.520,5.995/2.297,7.993/2.105} \draw[magenta] (\x,\y) circle (.07);
\draw[blue,thick] plot[smooth] coordinates {(0.000,3.000) (0.200,2.873) (0.400,2.773) (0.600,2.660) (0.799,2.533) (0.999,2.404) (1.199,2.280) (1.399,2.163) (1.599,2.051) (1.799,1.946) (1.998,1.845) (2.198,1.750) (2.398,1.660) (2.598,1.575) (2.798,1.493) (2.998,1.416) (3.197,1.343) (3.397,1.274) (3.597,1.209) (3.797,1.146) (3.997,1.087) (4.197,1.031) (4.396,0.978) (4.596,0.928) (4.796,0.880) (4.996,0.835) (5.196,0.792) (5.396,0.751) (5.595,0.712) (5.795,0.675) (5.995,0.641) (6.195,0.608) (6.395,0.576) (6.595,0.547) (6.794,0.518) (6.994,0.492) (7.194,0.466) (7.394,0.442) (7.594,0.420) (7.794,0.398) (7.993,0.377) (8.193,0.358)};
\foreach \x/\y in {0.999/2.404,1.998/1.853,3.997/1.090,5.995/0.633,7.993/0.396} \draw[blue] (\x,\y) circle (.07);
\node[magenta,right] at (4.8,2.75) {\small polarization $x$, $96$ Hz}; \node[blue,right] at (3.2,1.45) {\small polarization $z$, $552$ Hz};
\end{tikzpicture}
\end{center}

The pulses must be shorter than the coherence times, and this is a problem for the weak polarizations. With a linear radio frequency field of amplitude $50$ G, the durations of the inversions, compared to the coherence times, are as follows, in ms:

\begin{center}
\begin{tabular}{|c|c|c|c|}
\hline
&$x$&$y$&$z$\\
\hline
$159$ MHz, inversion and coherence time&0.06, 2.8&0.12, 0.72&0.14, 1.4\\
\hline
$230$ MHz, inversion and coherence time&0.07, 3.3&0.09, 2.9&0.63, 0.58\\
\hline
\end{tabular}
\end{center}

Thus at $230$ MHz, for the polarization $z$, the above echoes are not possible. There are $2$ ways of dealing with this. First, we can use the line at $159$ MHz, where the widths for $x$ and $y$ differ by a factor of $3.9$, and where both the pulses are short. Second, the inversion can be done along another axis, as follows:

\begin{proposition}
In the context of Proposition 11.4, if the inversion is done along an axis $j$, the signal of the coherence $\sigma_k$ becomes
$$exp\left(-\sum_ig_i\left[2F(t/2)-\varepsilon_{ij}\varepsilon_{ik}\big(F(t)-2F(t/2)\big)\right]\right)$$
with $g_i$ being the contribution of the noise along $i$, proportional to $(a_i-\varepsilon_{ik}c_i)^2$. The static electric phases cancel as before, and the decay rate for $t$ big is the same.
\end{proposition}

\begin{proof}
Here the pulse transforms $M$ into $\varepsilon_{jk}\sigma_jM^*\sigma_j$, up to a phase, which preserves $\sigma_k$, and conjugates the static phases. The first order terms, coming from the noise along $i$, are multiples of $i\sigma_i\sigma_k$, and get multiplied by $-\varepsilon_{ij}\varepsilon_{ik}$. Thus, when computing as before, the pairs of times on different sides of the pulse contribute with this sign, and this gives the formula. As for the last assertion, this follows from $F(t)=\beta t-\delta+o(1)$, which gives $F(t)-2F(t/2)=\delta+o(1)$.
\end{proof}

This was checked with the program {\tt echoaxes.py}, for the $9$ choices of $j,k$, with an agreement up to $0.003$. Thus, for the polarization $z$ at $230$ MHz we can use an inversion along $x$, which is almost $10$ times shorter. The preparation and the detection of the coherence remain slow for this polarization, but these need smaller pulses. Let us also mention that the pulses act on the nuclei whose frequencies are in a window of several kHz, and this is not a problem for the echoes. The clock lines can be studied in the same way, but this needs strong laser pulses. For another use of radio frequency fields against the electric widths, see \cite{kli}.

We can now summarize our results, for the perfect fluorine lattice. In the table below, the strong fields are along the principal axes, with the setting of section 8, the second row gives examples of narrow components, having at least $5\%$ of the strength of the line, and the biggest width being given in the last row, which is for $0.3$ T or more, with a drive of $20.9$ kHz. All the numbers are in Hz:

\begin{center}
\begin{tabular}{|c|c|c|c|c|c|}
\hline
line&a&b&c&d&e\\
\hline
zero field&349&857&646&356&433\\
\hline
strong field, best direction&12&18&3.6&20&$<1$\\
\hline
strong field, with drive, any axis&0.09&0.53&0.03&0.31&0.17\\
\hline
\end{tabular}
\end{center}

Here is the picture, on a logarithmic scale:

\begin{center}
\begin{tikzpicture}[yscale=.52]
\draw (0,-2)--(8.5,-2); \draw[->] (0,-2)--(0,3.4) node[above] {\small Hz};
\foreach \y/\n in {-2/0.01,-1/0.1,0/1,1/10,2/100,3/1000} {\draw[gray!40] (0,\y)--(8.5,\y); \draw (.06,\y)--(-.06,\y) node[left] {\tiny $\n$};}
\node[below] at (1.20,-2) {\small a\strut};
\fill[blue!70] (0.76,-2) rectangle (1.04,2.543);
\fill[brown!70] (1.06,-2) rectangle (1.34,1.079);
\fill[magenta!70] (1.36,-2) rectangle (1.64,-1.046);
\node[below] at (2.80,-2) {\small b\strut};
\fill[blue!70] (2.36,-2) rectangle (2.64,2.933);
\fill[brown!70] (2.66,-2) rectangle (2.94,1.255);
\fill[magenta!70] (2.96,-2) rectangle (3.24,-0.276);
\node[below] at (4.40,-2) {\small c\strut};
\fill[blue!70] (3.96,-2) rectangle (4.24,2.810);
\fill[brown!70] (4.26,-2) rectangle (4.54,0.556);
\fill[magenta!70] (4.56,-2) rectangle (4.84,-1.523);
\node[below] at (6.00,-2) {\small d\strut};
\fill[blue!70] (5.56,-2) rectangle (5.84,2.551);
\fill[brown!70] (5.86,-2) rectangle (6.14,1.301);
\fill[magenta!70] (6.16,-2) rectangle (6.44,-0.509);
\node[below] at (7.60,-2) {\small e\strut};
\fill[blue!70] (7.16,-2) rectangle (7.44,2.636);
\fill[brown!70] (7.46,-2) rectangle (7.74,0.000);
\fill[magenta!70] (7.76,-2) rectangle (8.04,-0.770);
\node[blue,right] at (9.2,2.2) {\small zero field}; \node[brown,right] at (9.2,1.2) {\small strong field}; \node[magenta,right] at (9.2,.2) {\small with drive};
\foreach \y/\c in {2.2/blue,1.2/brown,.2/magenta} \fill[\c!70] (8.8,\y-.2) rectangle (9.1,\y+.2);
\end{tikzpicture}
\end{center}

The last row corresponds to coherence times of about $0.6$ seconds or more, to be compared with the $0.4$-$0.7$ ms in zero field. Here we should mention that our simulations are over $2$-$4$ ms, so that these coherence times are extrapolations, and also that these numbers depend on the detuning, as explained in section 8, and on the site, as explained in section 9. In the second row, the choice of the direction is important, because a strong field in a wrong direction can make things worse. For instance for the line c, with the field along $y$ and the light across it, the memory integral $65$ and the slope $a_y+c_y=0.645$ give a width of $2.6$ kHz, which is $4$ times bigger than in zero field. As for the value $<1$ for the line e, this is for the field and the light along $x$, and comes from the fact that we have $a_x\simeq c_x$, up to the errors on the moments.

Finally, regarding the order of the experiments, we would suggest the following one, where each step prepares the next one:

(1) Measure the echoes for the quadrupole resonances of the ground state, starting with the line at $159$ MHz, with the field of the radio waves along several directions. This would give $s$, and would test the formula of the widths, with no clock laser involved, except perhaps for reading the populations.

(2) Measure the splitting of the clock lines in a field of $0.05$-$0.1$ T, where the components are separated by more than the electric widths. By Theorem 6.2 this gives the directions of the axes $x,y,z$, which are needed for everything else, and would also help in identifying the clock site. As an independent check, the splittings of each doublet must satisfy the relation in Theorem 1.5, which gives $\eta$.

(3) Put a field of $0.3$ T or more, either orthogonal to the mirror plane, for the line b, or on the cone from Theorem 11.1, for the line a, and drive the fluorines at $13$-$20$ kHz.

As for the clock lines in zero field, the forward scattering experiments proposed in \cite{kli} could be another way of measuring the coherence times, which according to our results should be of $0.4$-$0.7$ ms, in a way which is insensitive to the static disorder. The dependence on the line, with the order b,c,e,d,a for the magnetic widths, and with a and d being almost equal, the big effect of a magnetic field on the lines b and c, and the effect of a drive at the fluorine frequency, on all the lines, would be then the signature of the fluorine spins.

All these need crystals which are good enough, and with the electric widths being the main problem, for the moment. What we can say is that the fluorine spins, which look at first like a basic limitation for the clocks based on ${\rm CaF}_2$, are not one.

\end{document}